\documentclass[11pt,a4paper,twoside]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=17.5mm,bottom=22mm,
            includehead,headheight=14pt,headsep=13pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathptmx}
\usepackage{etoolbox,needspace,microtype,enumitem,titlesec,fancyhdr,caption,tikz}
\usepackage{booktabs}
\usetikzlibrary{calc,positioning,arrows.meta,decorations.pathreplacing}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\newcommand{\papertitle}{Two Conjectures on Domination in Cubic Graphs}
\newcommand{\paperauthors}{Zhen Liu and Chuanshu Wu}
\title{\papertitle}
\author{\paperauthors}
\date{}
\hypersetup{pdftitle={\papertitle},pdfauthor={\paperauthors},
  pdfsubject={Domination in 3-connected cubic graphs and cubic bipartite graphs},
  pdfkeywords={domination number, cubic graph, bipartite graph, connectivity, star partition}}
\setlist{leftmargin=2.05em,itemsep=2.4pt,parsep=1pt,topsep=3pt}
\setlist[itemize]{label=$\bullet$}
\titleformat{\section}{\large\bfseries}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.55em}{}
\titleformat{\paragraph}[runin]{\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{13pt plus 2pt minus 1pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 1pt}{3pt}
\titlespacing*{\paragraph}{0pt}{5pt}{.5em}
\newtheoremstyle{journal}{5pt}{5pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{journal}
\newtheorem{theorem}{Theorem}
\newtheorem{observation}[theorem]{Observation}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\BeforeBeginEnvironment{lemma}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{proposition}{\par\Needspace{4\baselineskip}}
\BeforeBeginEnvironment{theorem}{\par\Needspace{5\baselineskip}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{doi:~\detokenize{#1}}}}
\tikzset{dot/.style={circle,draw=black,line width=.6pt,fill=black,inner sep=0pt,minimum size=5.3pt},
emptydot/.style={dot,fill=white},cluster/.style={draw=black,line width=.6pt,rounded
corners=4pt,fill=black!4,minimum width=1.1cm,minimum height=.94cm,inner sep=1pt},
fig/.style={line width=.58pt,font=\small,inner sep=2pt,line cap=round,line
join=round},choice/.style={line width=1.35pt},missing/.style={densely dashed,line
width=.6pt}}
\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{19.5}{23}\selectfont\bfseries \papertitle\par}
\vspace{9pt}
{\large \paperauthors\par}
\endgroup
\vspace{9pt}

\begingroup
\small
\leftskip=1.8em
\rightskip=1.8em
\noindent\textbf{Abstract.}
We prove that every $3$-connected cubic graph of order $n$ has domination number at most
$\lfloor(n+1)/3\rfloor$, confirming a conjecture of Kelmans. We also answer a question of
Kostochka by proving that every cubic bipartite graph of order $n$ has domination number
at most $\lfloor n/3\rfloor$. The latter bound is attained by a connected graph of every
even order $n\ge 6$. Both proofs use exchanges in a minimum partition of the vertex set
into stars. In the bipartite case we combine these exchanges with the girth theorem of
Cheng, Shen and Zhang to show that a smallest counterexample has a three-edge cut
isolating a copy of $K_{2,3}$. Further exchanges along three-vertex paths then force
two minimum cuts of odd size to cross, a contradiction.\par
\par
\endgroup

\section{Introduction}
All graphs are finite and simple. A \emph{dominating set} of a graph $G$ is a set
$S\subseteq V(G)$ such that each vertex outside $S$ is adjacent to a vertex in $S$.
The minimum cardinality of a dominating set of $G$ is its \emph{domination number},
denoted by $\gamma(G)$. A graph is \emph{cubic} if each vertex has degree three.
For background and terminology we refer to Haynes, Hedetniemi and
Henning~\cite{Topics,Structures,Core}.

Reed~\cite{Reed} proved that $\gamma(G)\le 3n/8$ for every graph $G$ of order $n$
and minimum degree at least three. Dorbec, Henning, Montassier and
Southey~\cite{DHMS} gave another proof for cubic graphs. For connected cubic graphs, Bre\v{s}ar, Dravec and Henning~\cite{BDH} showed that the dominating set can
even be chosen independent with the same bound, except for $K_{3,3}$ and the
pentagonal prism.

For connected cubic graphs Reed conjectured that $\gamma(G)\le \lceil n/3\rceil$.
This holds for any graph with a Hamiltonian cycle, since $\lceil n/3\rceil$ vertices suffice to
dominate the cycle. For cubic graphs, however, even $2$-connectivity does not suffice.
We prove two strengthenings of Reed's conjectured bound under different hypotheses
on $G$. The first requires $3$-connectivity. The second requires only bipartiteness.

\subsection{Connectivity and Reed's conjecture}
Kostochka and Stodolsky~\cite{KS} disproved Reed's conjecture by constructing a
connected cubic graph on $60$ vertices that requires at least $21$ vertices to dominate.
They also gave a sequence of connected cubic graphs on $46k$ vertices with domination
number at least $16k$. In particular, the difference between $\gamma(G)$ and $n/3$
can grow linearly with $n$. In the other direction, for connected cubic graphs of
order $n>8$, Kostochka and Stodolsky~\cite[Theorem~4]{KSupper} proved the upper bound $4n/11$,
which Kostochka and Stocker~\cite[Theorem~4]{KStock} improved to $5n/14$.

The examples in~\cite{KS} have bridges. Kelmans~\cite[2.5]{Kel} showed
that the gap persists in their absence. For each $k\ge 3$ he constructed a
$2$-connected cubic graph of order $20k$ with domination number $7k$.
Stodolsky~\cite[Theorem~1 and Section~3]{Sto} gave another family of $2$-connected cubic graphs, with
$26k$ vertices and domination number at least $9k$, and asked whether there is a
$3$-connected counterexample. Kostochka and Stodolsky~\cite[Section~8]{KSupper}
asked whether Reed's conjecture holds for $3$-connected cubic graphs and for cubic
bipartite graphs.

There is a sharper bound in the Hamiltonian case. Cropper, Greenwell, Hilton and
Kostochka~\cite{CGHK} proved that, for each even $n\ge 4$, the largest domination
number of a Hamiltonian cubic graph of order $n$ is $\lfloor(n+1)/3\rfloor$.
This saves one vertex over the cycle bound exactly when $n\equiv 1\pmod 3$.
Kelmans~\cite[Conjecture~3.5]{Kel} conjectured that the same upper bound holds
for every $3$-connected cubic graph. Our first theorem proves his conjecture.

\begin{theorem}\label{thm:bound}
Every $3$-connected cubic graph $G$ of order $n$ satisfies
\[
                 \gamma(G)\le \left\lfloor\frac{n+1}{3}\right\rfloor .
\]
\end{theorem}

We use the equivalent edge formulation of Theorem~\ref{thm:bound}.
Indeed, $3$-connectivity implies $3$-edge-connectivity. Conversely, in a
$3$-edge-connected cubic graph each component left by deleting a separating set
sends at least three edges to that set. This rules out a cut vertex. A separating
pair would leave exactly two components, each sending three edges to the pair.
Adding to one component the vertex of the pair with at least two neighbors in it
would give an edge cut of size at most two.

\subsection{Bipartite graphs and the role of short cycles}
At the open problem session in Elgersburg in March 2009, Kostochka asked whether every cubic bipartite
graph of order $n$ satisfies $\gamma(G)\le n/3$, as reported by Dorbec and
Henning~\cite[Conjecture~6]{DH}. Henning~\cite{Henning} stated this question as
a conjecture. This formulation saves a vertex over $\lceil n/3\rceil$ whenever
$3$ does not divide $n$. We answer the question affirmatively.

\begin{theorem}\label{thm:main}
Every cubic bipartite graph $G$ of order $n$ satisfies
\[
                         \gamma(G)\le \left\lfloor\frac{n}{3}\right\rfloor .
\]
\end{theorem}

No connectivity assumption is needed in Theorem~\ref{thm:main}. On the intersection
of the two classes, its bound improves that of Theorem~\ref{thm:bound} by one when
$n\equiv 2\pmod 3$. This is precisely the residue class that will require a further
argument after we have eliminated small edge cuts in a minimum counterexample.

The \emph{girth} $g(G)$ of a graph $G$ containing a cycle is the length of a shortest cycle.
Since a bipartite graph has no odd cycle, a cubic bipartite graph without a
$4$-cycle has girth at least six. This observation connects Kostochka's question
with a second line of work on how the girth affects the domination number.
For a connected cubic graph of order $n$ and
girth $g=g(G)$, Kawarabayashi, Plummer and Saito~\cite{KPS} proved that the existence
of a $2$-factor gives
\[
       \gamma(G)\le \left(\frac13+\frac{1}{9\lfloor g/3\rfloor+3}\right)n .
\]
Kostochka and Stodolsky~\cite[Theorem~5]{KSupper} proved the bound
$(1/3+8/(3g^2))n$ without the $2$-factor assumption.
For cubic graphs of girth $g\ge 5$, L\"owenstein and Rautenbach~\cite{LR} obtained
$\gamma(G)\le (44/135+82/(135g))n$. This gives $\gamma(G)\le n/3$ for $g\ge82$
and strict inequality for $g\ge83$. Rautenbach and Reed~\cite{RR} and subsequently
Kr\'al', \v{S}koda and Volec~\cite{KSV} obtained bounds with leading coefficients
below $1/3$, the latter giving $0.299871n+O(n/g)$. Hoppen and
Wormald~\cite{HW} showed that a cubic graph of sufficiently large girth has an
independent dominating set of size at most $0.27942n$.

How large must the girth of a cubic graph be to guarantee
$\gamma(G)\le n/3$? In 2010 Verstra\"ete conjectured that girth at least six suffices, as reported in
\cite[Conjecture~5]{DH}. The threshold is sharp, since the generalized
Petersen graph $P(7,2)$ has girth five, order $14$ and domination number five
\cite[Figure~1]{DH}. Dorbec and Henning~\cite[Theorems~7--8, Corollary~9]{DH} proved the
bound for cubic graphs of girth at least six containing neither a $7$-cycle nor
an $8$-cycle. This includes all cubic graphs of girth at least nine and all cubic
bipartite graphs containing neither a $4$-cycle nor an $8$-cycle.

Cheng, Shen and Zhang~\cite[Theorem~1.5]{CSZ} proved Verstra\"ete's conjecture
by extending the weighted argument of Dorbec and Henning~\cite[Theorem~10]{DH}.
In this approach, a vertex of degree at most two already dominated
from outside a subgraph may be marked. It then needs no further domination
within the subgraph. This allows the induction to
keep track of vertices of degree less than three after a deletion.
In particular, Cheng, Shen and Zhang~\cite[Corollary~1.6]{CSZ} proved
Theorem~\ref{thm:main} for graphs without a $4$-cycle. Our task is thus to handle
cubic bipartite graphs containing a $4$-cycle. We use their result only at the
end of the proof of Proposition~\ref{prop:exist}, where we show that the absence
of a certain three-edge cut would rule out every $4$-cycle. The proof of
Theorem~\ref{thm:bound} is independent of the girth theorem.

\subsection{Sharpness}
Kelmans~\cite[Section~3]{Kel} constructed infinitely many $3$-connected cubic graphs
attaining the bound in Theorem~\ref{thm:bound} in each residue class modulo three.
The need for the extra vertex when $n\equiv 2\pmod 3$ can already be seen in the
eight-vertex M\"obius ladder. Label a cycle of length eight by $0,1,\ldots,7$ in order
and add the four edges joining opposite vertices. After the deletion of two vertices
we may assume they are $0$ and $j$, with $1\le j\le 4$. If $j=1$ the remaining
cycle edges form a spanning path, and otherwise the edge joining $1$ and $5$ connects the two remaining paths.
Thus the graph is $3$-connected. It has diameter two, so any two closed
neighborhoods intersect and together cover at most seven vertices. The set
$\{0,2,4\}$ dominates, giving equality. The cycle $0,1,2,3,4,0$ shows why this
example is excluded by the hypothesis of Theorem~\ref{thm:main}.

For Theorem~\ref{thm:main} we give connected examples of every even order $n\ge 6$.
Let $H_6$ be $K_{3,3}$, let $H_8$ be the cube and let $H_{10}=K_{5,5}-E(C)$ for a
spanning cycle $C$ of length ten. In each $H_j$ delete an edge $xy$, choosing $x,y$
at distance five along $C$ in the last case. Call $x,y$ the terminals. Each graph
$H_j-xy$ is connected. Indeed, its minimum degree is two and each color class
has only one vertex of degree two. Each component therefore contains at least
two vertices of each color, including a vertex of degree three in each color.
It follows that each component contains at least three vertices of each color,
whereas each color class has size at most five.

We claim that at least $\lfloor j/3\rfloor$ vertices of $H_j-xy$ are needed to
dominate its nonterminals. In $H_6-xy$ a single vertex misses a nonterminal of
its own color. In $H_8-xy$ a single vertex covers at most four of the six
nonterminals. In $H_{10}-xy$ two vertices dominating the eight nonterminals
would have disjoint closed neighborhoods of size four avoiding both terminals.
Since there are four nonterminals of each color, the selected vertices would
have opposite colors, say $u$ of the color of $x$ and $v$ of the color of $y$.
Then $xv,vu,uy$ are all absent from $H_{10}$, so $x,v,u,y$ occur consecutively
on $C$, contrary to the choice of $x,y$.

In fact, $\lfloor j/3\rfloor$ vertices suffice to dominate all of $H_j-xy$.
In $H_6-xy$ take one nonterminal of each color. In the cube take two
antipodal vertices, neither of them a terminal. Their closed neighborhoods
are disjoint and still have size four. For $H_{10}-xy$, number $C$ cyclically
from $0$ to $9$ with $x=0$ and $y=5$. Take $2,3,4$. Their open neighborhoods
are $\{5,7,9\}$, $\{0,6,8\}$ and $\{1,7,9\}$, respectively.

Write $n=6t+j$ with $t\ge 0$ and $j\in\{6,8,10\}$. Arrange $t$ copies of $H_6-xy$
and one copy of $H_j-xy$ in cyclic order, with all copies of $x$ in the same color
class. Join $y$ in each copy to $x$ in the next. For a single copy this restores
the deleted edge. The resulting graph is connected, cubic and bipartite. Every
nonterminal must be dominated from its own copy, and the union of the sets
just described dominates the whole graph. Its domination number is therefore
$2t+\lfloor j/3\rfloor=\lfloor n/3\rfloor$.

\subsection{Outline of the proofs}
Our starting point is the star partition associated with a dominating set,
as in Reed~\cite{Reed}. Assign each vertex outside the set to a neighbor in it
and take the assigned vertices as the leaves of a star centered at that neighbor. Conversely, the centers of the stars dominate the
graph. In a minimum star partition of a cubic graph, a singleton contributes
two to $3\gamma(G)-n$, an edge contributes one, a three-vertex path contributes
zero and a claw contributes minus one. Our two targets are therefore
\[
  3\gamma(G)-n\le 1 \quad\text{and}\quad 3\gamma(G)-n\le 0,
\]
respectively. The difficulty is to control parts of order one or two when there
are many paths of order three between them.

Suppose a singleton $x$ is adjacent to an end $u$ of a path $uvy$ in the partition.
Replacing these parts by the path $xuv$ and the singleton $y$ moves the singleton
without changing the number of parts. Section~\ref{sec:moving} organizes the
possible moves in a tree. It also explains how to treat an edge by exchanging
an edge and a path for a singleton and a claw. Suppose that $G-z$ has a partition into $r$ three-vertex paths. The $r$ centers
dominate $G-z$, but they may miss $z$. To dominate $G$ with $r$ vertices we
seek a dominating set of $G-z$ of size $r$ containing a neighbor of $z$. Section~\ref{sec:connected}
proves a lemma on three-edge cuts that makes this possible under
$3$-edge-connectivity and completes the proof of Theorem~\ref{thm:bound}.

For Theorem~\ref{thm:main} we consider a smallest counterexample $G$.
Section~\ref{sec:two} shows that $G$ is $3$-edge-connected, has order $3k+2$
and needs $k+1$ vertices to dominate it. Consider a three-edge cut with sides
of orders $3a+2$ and $3b$. To dominate $G$ with $a+b$ vertices it would suffice
to dominate all but one endpoint of the cut on the first side with $a$ vertices
and to dominate the second side with $b$ vertices including the opposite endpoint.
In Section~\ref{sec:cuts} we prove, in particular, that the second side
can be partitioned into three-vertex paths and that none of its minimum
dominating sets contains two endpoints of the cut.

In Section~\ref{sec:local} we show that a cut with these side orders exists.
Otherwise we can move the center of a claw to any vertex $c$ of one color
class, while ensuring that deleting $c$ and its neighbors leaves a graph of minimum
degree at least two.
A $4$-cycle through $c$ makes this impossible, since its opposite vertex would
have at most one remaining neighbor. The girth theorem then applies.
Section~\ref{sec:five} shows that an inclusion-minimal side of order two
modulo three induces $K_{2,3}$.

Deleting this copy and its three outside neighbors leaves three pairs of
vertices on the boundary. In Section~\ref{sec:remainder} we choose one vertex
from each pair so that the rest can be partitioned into three-vertex paths.
Starting from each of the three chosen vertices in turn, we use the same
partition to force a six-cycle and then two crossing minimum cuts of size
three. A parity argument gives the final contradiction.

\Needspace{8\baselineskip}
\section{Exchanges in star partitions}\label{sec:moving}

We follow the notation of Dorbec and Henning~\cite[Section~3]{DH}.
For a graph $G$, let $n(G)=|V(G)|$, and write $\deg_G(v)$ for the degree of $v$.
The open and closed neighborhoods of $v$ are $N_G(v)$ and
$N_G[v]=N_G(v)\cup\{v\}$, respectively. We omit the subscript when the
graph is clear. A graph is \emph{subcubic} if every vertex has degree at most three.
We write $P_n$ and $C_n$ for the path and the cycle on $n$ vertices.

For $S\subseteq V(G)$, let $G[S]$ be the subgraph induced by $S$ and let
$G-S=G[V(G)\setminus S]$. We write $G-v$ when $S=\{v\}$. We often identify
a vertex set with the subgraph it induces. For $\emptyset\ne S\subsetneq V(G)$,
the edges with just one end in $S$ form the cut $\partial S$. The two sets
$S$ and $V(G)\setminus S$ are its \emph{shores}.

To \emph{prescribe} a vertex is to require its inclusion in the dominating set.
To \emph{expose} $v$ is to dominate all vertices except possibly $v$.
More generally, vertices exempt from domination may still be chosen. This is
the convention for marked vertices in~\cite[Section~4]{DH}.

A \emph{tiling} of $S$ is a partition of $S$ into copies of $P_3$, that is,
a $P_3$-factor of $G[S]$. We allow the empty tiling. A claw is a $K_{1,3}$.
Paths and stars need not be induced. When we attach a vertex as a leaf in a
tiling, only the specified edge is used there. All other edges remain available
for domination in the original graph.

In a star partition of a subcubic graph $F$, let $h,b,s$ count the singletons,
single edges and claws, respectively. Every other part is a $P_3$. Either end
of a single edge can serve as its center. A partition is \emph{minimum} if it
has as few parts as possible.

By the correspondence with dominating sets in Section~1, the minimum number
of parts is $\gamma(F)$. Counting vertices in a minimum partition gives
\begin{equation}\label{eq:excess}
  3\gamma(F)-n(F)=2h+b-s.
\end{equation}

A \emph{small part} is a singleton or a single edge. Among minimum partitions
we minimize $h+b$ and call the resulting partition \emph{optimal}.
We use this choice throughout, including for bipartite graphs.
In particular, any exchange that replaces an edge and a $P_3$ by a singleton and a claw
preserves optimality.

\subsection{Blocks and trees}\label{sec:growth}
A singleton is a \emph{block}. Recursively, arrange $3r+1$ disjoint sets in cyclic order,
with $r\ge1$, and join consecutive sets by edges. The sets in positions $0,3,\ldots,3r$ may
be any blocks, and the others are singletons. Their union is a block. At a position the two
connecting edges may use different vertices. This recursive meaning of \emph{block} will be
used throughout. We always allow additional edges. A block is connected and has no bridge,
since at every step all connecting edges lie on a cycle. Write its order as $3a+1$ and call
$a$ its \emph{parameter}. A block is \emph{critical} if $a$ vertices do not suffice to
dominate it.

\begin{lemma}\label{lem:block}
A block is tileable after deleting any one vertex or after attaching two new leaves at
arbitrary vertices, possibly at the same vertex. Thus with $a$ vertices we can expose any
given vertex, and with $a+1$ we can prescribe any two vertices and dominate the block.
\end{lemma}

\begin{proof}
For a singleton the two assertions use the empty tiling and a single $P_3$,
respectively.
Induct on the construction. Three consecutive positions can be tiled together. Each end
supplies one vertex as a leaf to the middle position, and its remainder is tiled by the
deletion rule. This proves both assertions if only one position is affected, by grouping the
remaining positions in threes.

For leaves at different positions the arc lengths modulo three are $0,1$ or $2,2$. In the
first case each attachment position takes a vertex from its immediate neighbor along the arc
of length divisible by three. In the second case both take a vertex from the next position
in the same cyclic direction. Each now has two leaves. The two supplying positions can be
tiled after the deletions and all remaining runs have lengths divisible by three. The
assertion about domination follows because the neighbor of a new leaf is a center in every
tiling.
\end{proof}

Consider a tree whose nodes are disjoint blocks, called \emph{node blocks}. Each tree edge,
called a \emph{link}, is realized by a path $xuvy$ between its node blocks. All inner
vertices $u,v$ are distinct over the links and lie outside the node blocks. We also write $T$ for the union of the node blocks and the paths
representing the links. Edges not used by this
representation are still available unless explicitly deleted. A \emph{node vertex} is a
vertex of a node block. If the nodes have parameters $a_1,\ldots,a_r$, then $n(T)=3d+1$, where
$d=\sum_i a_i+r-1$ is the parameter of $T$.

\begin{lemma}\label{lem:tree}
Both rules of Lemma~\ref{lem:block} hold for a tree when deletions and attachments are
restricted to node vertices. In particular, when exposing a vertex of the root block we may
prescribe on each link the inner vertex nearer the child.
\end{lemma}

\begin{proof}
For a deletion or two attachments at the same node, root the tree there
(Figure~\ref{fig:root}). Each inner vertex nearer a child takes its mate and the attachment
in the child block as leaves. Tile the rest of that block by deletion. For attachments at
different nodes, first treat the path between them as the arc of length divisible by three
in Lemma~\ref{lem:block}, counting each node block and each inner vertex as one position.
Direct all branches away from this path and apply the same construction there.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fig,x=1cm,y=1cm]
\foreach \offset/\root/\which/\flag in {0/A/v/0,7.4/B/u/1}{
 \begin{scope}[xshift=\offset cm]
 \node[cluster,minimum width=1.5cm] (a) at (0,0) {$A$};
 \node[cluster,minimum width=1.5cm] (b) at (4.75,0) {$B$};
 \node[emptydot,label=above right:$x$] (x) at (a.east) {};
 \node[emptydot,label=above left:$y$] (y) at (b.west) {};
 \node[emptydot,label=above:$u$] (u) at (1.83,0) {};
 \node[emptydot,label=above:$v$] (v) at (2.92,0) {};
 \draw[missing] (x)--(u)--(v)--(y);
 \node[dot] at (\which) {};
 \ifnum\flag=0
  \draw[choice] (u)--(v)--(y);
 \else
  \draw[choice] (x)--(u)--(v);
 \fi
 \node at (2.375,-.82) {Root in $\root$};
 \end{scope}}
\end{tikzpicture}
\caption{The same link with the root on either side. The heavy edges form the path across the link, and the filled vertex is its center.}\label{fig:root}
\end{figure}

\paragraph{Growing a tree.}

In a subcubic graph $F$ suppose a vertex set $U$ of order $3a+1$ is partitioned into a singleton
and copies of $P_3$, and cannot be dominated within $F[U]$ by $a$ vertices.
Begin with the singleton as the only node. More generally we may start
with any prescribed tree in $U$ and any tiling of its complement
in $U$. When starting from a specified singleton we require it to
be a node vertex of the prescribed tree.
Apply the following operations as long as possible.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a node vertex $x$ is adjacent to an end $u$ of an unused path $uvy$,
add the link $xuvy$ with new node $\{y\}$.
\item If an edge joins distinct nodes, combine the nodes and inner
vertices on the tree path between them into one block. This path
and the extra edge give exactly the cycle in the definition.
\end{enumerate}
The procedure terminates since (a) consumes a $P_3$ and (b)
decreases the number of nodes. At every stage the outside of the
tree in $U$ is tiled and the tree can be tiled except for any one
node vertex. In particular no node vertex can be adjacent to the center of an unused
$P_3$. Such a center would cover the exposed vertex, so $a$ vertices
would dominate $U$.

Deleting a link with inner vertices $u,v$ leaves two subtrees.
The one containing the attachment of $u$ is the $u$-side.
Each inner vertex $u$ has node neighbors only on its own side.
Otherwise root the tree at a node
neighbor on the $v$-side and expose that neighbor. The rooting rule
chooses $u$ and again saves a vertex.
It follows that we can attach each inner vertex to any of its node
neighbors independently. Indeed, changing one end rejoins the same two
components and the same argument applies to the resulting tree.
We call a simultaneous choice of attachments a \emph{realization}.
All realizations have the same node blocks and pairs of inner vertices.

We call the tree \emph{completed} when neither operation applies. At every stage each node
block is critical. Indeed, if it could be dominated with its parameter, rooting at this
block and tiling all branches and unused copies of $P_3$ would dominate $U$ with $a$ vertices.

In a minimum partition we may take $U$ to consist of a singleton and all parts of order three. We can
also grow trees simultaneously from several singletons, using a common supply of unused
copies of $P_3$. A node vertex cannot be adjacent to a vertex of another tree. For two node vertices, expose
both and select just one. For an inner vertex of a different tree, root that tree so as to
select the inner vertex and expose its neighbor in the first tree. Each exchange saves a
part. For the same reason, a node vertex cannot be adjacent to an end of an edge part, since we can
select that end as its center.

Consequently, at completion every edge from a node vertex to a vertex outside its tree leads
to a claw leaf. A claw center has all three neighbors in its part. In an optimal
partition any one tree meets at most one claw in this way. Otherwise give the tree one leaf
from each of two claws, using Lemma~\ref{lem:tree}. This leaves two copies of $P_3$ in place of the
claws and removes a singleton at unchanged cost, contradicting optimality.

\subsection{Counting incidences}
A link may have several possible attachments at either end. In growing a
tree we retain all edges of the current graph within each node block,
including chords, unless an edge is explicitly omitted. At a vertex $x$
of a node block $P$ count $3-\deg_P(x)$ \emph{slots}, using these retained
edges. An edge leaving $P$ uses one slot at its end in $P$. A deleted
edge leaves a slot at each end that is a node vertex. Thus in a cubic
ambient graph $G$, if $r$ edges of $G[V(P)]$ are omitted, the initial count is
\[
 \sum_{x\in V(P)}(3-\deg_P(x))=|\partial_G V(P)|+2r.
\]
Initially each node forms a group. When we contract a link we merge the
two groups and erase all their slots leading to its two inner vertices.
The other slots remain.

\begin{lemma}\label{lem:merge}
Suppose every simultaneous choice of attachments gives a tree. As long as a link remains,
some link has just one possible group at each end. Contracting such links successively, a
merge with input counts $d_1,d_2$ has output
\begin{equation}\label{eq:merge}
             (d_1-i)+(d_2-j),\qquad 1\le i,j\le 2.
\end{equation}
\end{lemma}

\begin{proof}
Fix one realization. Form a digraph on the links by putting an arc from $e$ to $f$ if
changing one end of $e$ can move it along a tree path containing $f$. Such a path avoids
$e$. If there is a directed cycle, take a shortest one and make all changes witnessing its
arcs simultaneously, which is permitted by hypothesis. Contract the
unchanged links in the original tree. The two new ends of each changed link
are at distance two in this contracted original tree. Indeed the path between
them uses the link itself and the next cycle link, but no other cycle link
by shortestness. Every changed link now joins vertices of the same color
in the bipartition of that tree, contradicting connectivity. A sink
therefore exists and gives the desired link. After its contraction the
independent choice property persists, by lifting choices before contracting.
Formula~\eqref{eq:merge} follows since the two inner vertices are adjacent and each has at
most two other neighbors.
\end{proof}

Call each summand in~\eqref{eq:merge} a \emph{contribution}. Each group, together with the links already contracted in it,
is itself a tree. For a tree of blocks, the new parameter at a merge is the sum of the two previous
parameters plus one. The count in~\eqref{eq:merge} uses only the independence of the choices
and the degree bound, so it will also apply when one node is a more general vertex set. The
same arguments apply to subtrees when we restrict the choices to the subtree and keep all
other links fixed.

\paragraph{Basic count.}
Assume the independent choices of Lemma~\ref{lem:merge}. Suppose every
initial block has at least three slots and no two slots of a three-slot block
lead to the same inner vertex. Each contribution is at least two, every merged group has at
least four slots, and the counts never decrease. Indeed, if a merge
uses $i$ slots of the group we follow and the other side contributes
$c$, the increase is $(2-i)+(c-2)$, a sum of two nonnegative terms.
In a $3$-edge-connected cubic graph both initial conditions hold for a tree
with a link. Indeed, a three-slot block has three cut edges and no omitted
internal edge. Adjoining a common inner neighbor would leave at most two
cut edges, with another node still outside.

\subsection{Sides of a link}\label{sec:far}
An inner vertex with just one neighbor among the node vertices is a \emph{port}. For an
inner vertex $u$, deleting its link gives a near side and a far side, the former incident
with $u$. Among all realizations choose one in which the far side has
the most nodes. Write $N,D$ for the near and far sets of nodes. No node
vertex in $D$ can be adjacent to an inner vertex of a link internal to $N$.
Indeed, by independent reattachment this could only be the end on
the side containing $D$. Moving it to $D$ would transfer the opposite
branch into $D$, a contradiction. Thus the $|N|-1$ internal links of
$N$ stay within $N$ in every realization. They are acyclic and therefore
connect $N$. The end at $u$ must also stay in $N$. Hence every possible
far side is contained in $D$, which we call the \emph{maximum far side}.

We can therefore contract $N$ first. Indeed, all attachments
of its internal links lie in $N$, so Lemma~\ref{lem:merge}
applies there. At the last merge the side disjoint from $N$
lies entirely in $D$. Thus $D$ retains at least two final
slots under the basic count. More generally, any set of slots
meeting both sides of every last merge meets $D$.

The first merge involving the contracted $N$ uses the link
of $u$, the only link leaving $N$ in the chosen realization.
If $u$ is a port, this merge consumes one slot of $N$ and
adds at least two under the basic count.

We record three useful consequences.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Using one more vertex than the parameter, we may prescribe $u$ and two given far node vertices. The far side receives two leaves at the prescribed vertices. The near side exposes an attachment of $u$, which takes that attachment and its mate as leaves.
\item Under the basic count, if four slots remain and $u$ is a port,
then in a realization attaining the maximum far side its near side
is one initial three-slot block $P$ by the preceding
bound. No other port is attached to $P$, since all later merges
must use two slots on the side containing $P$.

\item Let $x,y$ lie in different nodes. Fix a link on the path between them
in the chosen realization. With the parameter alone we may prescribe $y$,
leaving only $x$ and the inner vertex of this link nearer $x$ possibly
undominated. Omit both inner vertices. If the two sides have parameters
$d_x,d_y$, expose $x$ with $d_x$ vertices and prescribe $y$ and an attachment
of the omitted link with $d_y+1$ vertices on the other side. The total is
$d_x+d_y+1$, the parameter of the tree. On branches off the path we may
still choose every inner vertex nearer its child.
\end{enumerate}

\subsection{Passing through a block}\label{sec:pass}
A \emph{chain} is a sequence of disjoint blocks with an edge between
consecutive blocks. It is divided into groups of three consecutive
positions $u,v,C$, where $u,v$ are singletons. A vertex following the chain
lies outside it and has a neighbor in its last block. Each group is tileable. We can
\emph{shift} the chain by dropping its first vertex and appending
a following vertex. In each new group $v,C,u'$ the block $C$
takes both neighbors as leaves by Lemma~\ref{lem:block}.

We also use the following \emph{backward rule}. If a selected
outside vertex has a neighbor in the last block, we can dominate the chain
at the tiling cost and select its first vertex. Work backwards,
choosing $u$ and exposing in $C$ the vertex covered from the
next group or from outside. Each step costs $1+(n(C)-1)/3$.

\begin{lemma}\label{lem:direction}
Let $B$ be a block of order $3a+1$ and $x,y\in B$.
Either $a$ vertices suffice to prescribe $y$ and expose $x$,
or $B-x$ contains a chain starting at $y$ followed by $x$,
with tileable remainder. Allow the empty chain if $x=y$.
\end{lemma}

\begin{proof}
Induct on $n(B)$, taking the empty chain if $x=y$.
Set aside the position $X$ containing $x$ on the defining cycle
of $B$ and group the remaining positions in consecutive threes.

\emph{Passing through a triple.}
Consider disjoint blocks $L,M,R$ joined in this order, each smaller
than $B$, and an entry vertex $z$ in their union. We claim that
we can either dominate the triple with $z$ prescribed at the tiling
cost, or find a chain starting at $z$ with tileable remainder in
the triple and with the whole of $L$ or $R$ as its last position.
We call this last position the exit. For entry in an end block we
require the opposite exit. We prove the claim by induction on $n(M)$.

For entry in $L$, write $pp',q'q$ for the joining edges, with
$p\in L$, $p',q'\in M$, $q\in R$. Apply the outer induction in
$L$ from $z$ towards $p$. A prescription extends by taking the
centers of tilings of $M$ with $p,q$ as leaves and of $R-q$.
Given a chain $C$ instead, apply the outer induction in $M$ from
$q'$ towards $p'$. For a prescription in $M$, choose $p$ to cover
$p'$, use $q'$ to cover $q$, and apply the backward rule to $C$.
Tile the part of $L-p$ outside $C$ and also $R-q$. This costs
$1+\sum_{P\in\{L,M,R\}}(n(P)-1)/3$ selections, as required.
For a chain $D$ in $M$, take
\[
                 C,\ p,\ p',\ \overleftarrow D,\ R .
\]
If $D$ has $3j$ positions, its $i$th position becomes position
$3j+3-i$ after $C$, so nonsingletons still occupy multiples of
three. If $D$ is empty then $p'=q'$. Both remainders are tileable.
Entry in $R$ is symmetric.

For $z\in M$ with $M$ a singleton, use the path centered at $z$
and tile the remainders of the end blocks. Otherwise partition
the cycle of $M$ as in Lemma~\ref{lem:block}, using $L,R$ in
place of the two leaves and keeping each as a whole end block.
Each new triple has a smaller middle block, so the inner induction
applies. The two examples below show the partitions for arc lengths
$3,4$ and $2,2$, respectively. Numbers denote positions on the cycle
of $M$, and heavy edges join members of the same triple.
\[
\begin{tikzpicture}[fig,baseline=(current bounding box.center),x=1.04cm,y=1cm,
  posnode/.style={draw,circle,fill=white,minimum size=14pt,inner sep=0pt},
  endblock/.style={draw,rounded corners=2pt,fill=black!6,minimum width=18pt,minimum height=14pt}]
 \foreach \n/\a/\dx in {6/3/0,3/2/8.25}{
  \begin{scope}[shift={(\dx,0)}]
   \draw[rounded corners=5pt,densely dashed] (0,0)--(0,-.58)--(\n,-.58)--(\n,0);
   \draw[densely dashed] (0,0)--(\n,0);
   \draw[line width=1.8pt] (0,.77)--(0,0)--(1,0) (\a,.77)--(\a,0);
   \draw[line width=1.8pt] (2,0)--(3,0);
   \ifnum\n=6
     \draw[line width=1.8pt] (4,0)--(6,0);
   \fi
   \foreach \i in {0,...,\n} \node[posnode] at (\i,0) {$\i$};
   \node[endblock] at (0,.77) {$L$};
   \node[endblock] at (\a,.77) {$R$};
  \end{scope}}
\end{tikzpicture}
\]
Start in the triple containing $z$. An exit through $L$
or $R$ finishes the construction. At any other exit follow its
unused cycle edge to enter the next triple.

To see that no triple is revisited, observe that a triple of three
consecutive cycle positions, once entered at an end, can only be
traversed in the same direction or yield a prescription. If $L,R$
attach at the same position $A$, the triple $L,A,R$ has no exit
along the cycle. Otherwise each attachment position is the middle
of a triple with one external end and one neighboring cycle position
as its other end. Entry at this neighboring position forces an
external exit or a prescription. Thus a return would require a
full turn, passing through both attachment positions as middles
and leaving each through its neighboring end in the direction of
travel. This holds also for a starting triple of this kind since
$z\in M$. Each arc would then have one such neighboring end and
whole triples between the attachments, hence length $2$ modulo
three. A singleton middle would have stopped the traversal with a
prescription. But two nonsingletons have indices differing by a
multiple of three, so one arc has length divisible by three.
This excludes a return.

Concatenate the successive chains. A prescription at any step
extends back along the preceding chain by the backward rule.
All unused triples and all remainders are tileable, proving the claim.

Now start at $y$ in $B$. Each exit leads towards $X$ without a
reversal by the end-entry rule. On reaching $X$, possibly at the
start, apply the outer induction there towards $x$. Append the
resulting chain or propagate a prescription backwards as above.
If a prescription was obtained before reaching $X$, tile $X-x$.
In all cases the unused triples and remainders tile, giving the
stated alternatives.
\end{proof}

\subsection{Moving a part of order two}
To move an edge within a set $S$ of order $3m+2$, we seek the property
\begin{equation}\label{eq:leaf}
 \forall x\in S\quad\exists p\in S\cap N(x)\quad
       \text{such that } S-\{x,p\}\text{ is tileable}.
\end{equation}
Equivalently, $S$ is tileable after attaching one leaf anywhere.
Thus $m+1$ vertices suffice to prescribe any vertex and dominate
$S$. In the second tree below the vertices of $S$ also count as
node vertices.

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:expand}
Let $F$ be a connected subcubic graph with an optimal partition.
Distinguish any small part and fix all other small parts. Consider
all optimal partitions whose small parts are the fixed ones and
one additional singleton. Assume that every completed tree grown from that singleton,
including one started with a prescribed initial tree, satisfies both conditions below.

\begin{enumerate}[label=\textup{(\roman*)}]
\item At least two leaves of one claw have neighbors among the node vertices.
\item For each inner vertex, at least one claw leaf has a node neighbor on its maximum far side.
\end{enumerate}

Then there is a tree with one distinguished node $S$ satisfying~\eqref{eq:leaf} and all
other nodes blocks. Its links admit independent reattachment, and every neighbor in $F$ of a
node vertex outside its own node is an inner vertex of this tree. If there is no link, then
$S=V(F)$. In that case the original partition consists of copies of $P_3$ and either
a single edge or a singleton and a claw, according to the distinguished part.
\end{lemma}

\begin{proof}
\emph{The first tree.}
Whenever a partition and a completed tree $T$ as in the hypotheses exist,
let $\tau$ be the unique claw met by $T$. We show that $A=T\cup V(\tau)$
satisfies~\eqref{eq:leaf}. Attach a new leaf.
\begin{itemize}
\item At a node vertex give $T$ the new leaf and one claw leaf.
\item At an inner vertex $u$, give $u$ the new leaf and its
near attachment. Tile the near side after deleting that
attachment. Give the maximum far side the mate of $u$ and
a claw leaf by (ii).
\item At a claw leaf adjacent to a node vertex, take both the new
leaf and that vertex as its leaves and tile the rest of $T$.
\item At the claw center or a claw leaf adjacent to no node vertex,
use the new leaf, the center and one claw leaf in a $P_3$,
leaving two claw leaves that $T$ can take by (i).
\end{itemize}
In each of the first three cases the remaining claw vertices form a $P_3$. All these tilings follow from Lemma~\ref{lem:tree}.

\emph{The second tree.}
For a distinguished edge take its ends as $A$. For a distinguished
singleton grow the first tree from it in the original partition and take $A$ as above. Let $U$ consist of $A$ and all remaining
copies of $P_3$, keeping the other parts fixed. Maximize $|S|$ subject to
$A\subseteq S\subseteq U$, \eqref{eq:leaf} and tileability of $U-S$.
For $|S|=3m+2$ this leaves $m+1$ parts for $S$, since the
original partition of $U$ had only copies of $P_3$ apart from one edge
or a singleton and a claw.

Grow a tree rooted at $S$ using the remaining copies of $P_3$. Combine cycles missing $S$ as before.
A cycle through $S$ would enlarge $S$. Indeed, number its positions $0,\ldots,3l$ starting
at $S$. For a leaf added at $S$, tile the remaining positions in threes. For a leaf at
position $j\ne0$, give $S$ one vertex from position $1$ or $3l$ and tile the remainder of
that supplying position. Pair $j$ with a neighbor in the remaining run so that both leftover
runs have lengths divisible by three. The run $2,\ldots,3l$ permits residues $2,0$ for $j$,
and $1,\ldots,3l-1$ permits residues $1,2$. The neighbor supplies the second leaf at $j$.
All off-cycle branches tile outwards. This contradicts maximality.

Write a path of the second tree as
\begin{equation}\label{eq:secondpath}
 S,u_1,v_1,B_1,\ldots,u_l,v_l,B_l,\qquad B_0=S.
\end{equation}

Fix $x_l\in B_l$ and choose $x_{i-1}\in B_{i-1}$ adjacent to $u_i$ for $1\le i\le l$. We
allow $l=0$. If $x_l$ is adjacent to a vertex of a fixed part outside $U$, give this neighbor to the
path as an extra leaf. For $l>0$, give $S$ the vertex $u_1$, the intermediate blocks $B_i$
the vertices $v_i,u_{i+1}$, and the last block $v_l$ and the extra leaf. For $l=0$ the leaf
goes directly to $S$. This tiles the path with the extra leaf, and all branches tile
outwards. Taking a fixed singleton saves a part. Taking a claw leaf leaves a $P_3$ and
eliminates one small part. Taking an end of a fixed edge turns it into a
singleton. In both of the latter cases the cost stays the same and the
number of small parts decreases by one, since the small part in $U$ disappears.
Each case contradicts optimality.

\emph{A path and its complement.}
Consider any sequence of disjoint positions in $U$ of the form
\eqref{eq:secondpath}, joined by the indicated edges, whose complement in
$U$ is tileable. We claim that in every such complementary tiling no
center has a neighbor in $B_l$. The assertion depends only on these
positions and the complementary tiling, so it remains available after
reattaching a link. Suppose a center $w$ is adjacent to $x_l$.

Choose $p$ adjacent to $x_0$ in $S$ so that $S-\{p,x_0\}$ is
tileable. Leave $p$ as a singleton, tile $S-\{p,x_0\}$ and use
\[
 x_{i-1}u_iv_i\quad\text{and a tiling of }B_i-x_i
 \qquad (1\le i\le l).
\]
This leaves exactly $x_l$ free. Give it to $w$ as a third leaf
to obtain a claw $\sigma$.
In $U$ we now have a singleton, one claw and otherwise copies of $P_3$.
In either initial case the number of parts and $h+b$ are unchanged.
Thus we have an optimal partition with the fixed small parts and
one further singleton $p$, as required.

\emph{Reaching the claw.}
Suppose $l>0$. Concatenate the groups $x_{i-1},u_i,v_i$
in order, following each by a chain in $B_i$ from a neighbor
$y_i$ of $v_i$ towards $x_i$ as in Lemma~\ref{lem:direction}.
At the first prescription outcome, choosing $y_i$ covers $v_i$,
and $x_i$ is covered by $u_{i+1}$ or, at the end, by $w$.
Keep the suffix unchanged and tile all unused portions of
earlier blocks. The backward rule on the chain through $v_i$
selects $x_0$ at the tiling cost. Since the prescription in
$B_i$ uses only the allowance for $B_i-x_i$, discarding
$p$ saves a part, a contradiction.

Thus we obtain a chain from $x_0$ followed by $x_l$.
Retile each $B_i-x_i$ using the groups in its chain and a tiling of
the remainder. This preserves $p$, $\sigma$ and the number of parts of
each order. Starting with $\{p\}$, use each successive group as two
inner vertices and a new node. This gives a prescribed initial tree
meeting $\sigma$ with the rest outside $\sigma$ tiled. For $l=0$ use
$\{p\}$ alone, which is adjacent to $x_0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fig,x=1.23cm,y=1cm]
\draw[rounded corners=3pt,fill=black!6] (-.32,-.29) rectangle (1.32,.50);
\draw (0,0)--(8,0);
\node[cluster,minimum height=15pt,minimum width=20pt,fill=white] at (6,0) {$C$};
\foreach \i/\v in {0/p,1/x_0,2/u_1,3/v_1,4/y_1,5/f,7/x_1}{
 \node[emptydot,label=above:$\v$] at (\i,0) {};}
\draw[choice] (8.79,.59)--(8,0)--(8.79,-.59);
\foreach \i in {-.59,.59}{\node[emptydot] at (8.79,\i) {};}
\node[dot,label=above:$w$] at (8,0) {};
\node at (8.46,-1.04) {$\sigma-x_1$};
\node at (.5,-.61) {in $S$};
\foreach \a/\b in {1/3,4/6}{
  \draw[decorate,decoration={brace,amplitude=4pt}]
       (\a-.30,.61)--(\b+.30,.61);}
\foreach \a/\b in {2/4,5/7}{
  \draw[decorate,decoration={brace,mirror,amplitude=4pt}]
       (\a-.30,-.33)--(\b+.30,-.33);}
\node at (2,1.07) {$(x_0,u_1,v_1)$};
\node at (5,1.07) {$(y_1,f,C)$};
\node at (3,-.80) {$(u_1,v_1,y_1)$};
\node at (6,-.80) {$(f,C,x_1)$};
\end{tikzpicture}
\caption{The shift for $l=1$. The upper braces show the two groups of
the chain starting at $x_0$. The lower braces show the groups after
dropping $x_0$ and appending $x_1$. The heavy edges form the path
$\sigma-x_1$.}
\label{fig:chain}
\end{figure}

\emph{Enlarging $S$.}
Let $A_0$ be the union of this tree and $\sigma$. Its intersection
with $S$ is $\{p,x_0\}$, so $S-A_0$ is tiled. For $l>0$, tile $A_0-S$
by taking $\sigma-x_l$ and shifting the chain, dropping $x_0$ and
appending $x_l$ (Figure~\ref{fig:chain}). For $l=0$ the vertex $x_0$
is already a leaf of $\sigma$, and $A_0-S$ is just $\sigma-x_0$.
Each unused copy of $P_3$ in $U-A_0$ lies wholly in $S$ or wholly outside it.

Complete the first tree. Each extension adds one of these
copies of $P_3$ and mergers preserve node vertices, so $\sigma$ remains
the unique claw met. Hence the completed tree together with
$\sigma$ gives a set $A'$ satisfying~\eqref{eq:leaf}, with
$S-A'$, $A'-S$ and $U-(S\cup A')$ all tileable.
Indeed, every added path lies wholly inside or wholly outside $S$,
so each of the three differences inherits a tiling.
For a leaf added to $S\cup A'$, apply~\eqref{eq:leaf} to a set
containing its attachment and tile the difference. Thus $S\cup A'$
is another candidate for $S$. It is strictly larger, since it contains
the three vertices of $\sigma-x_l$ outside $S$, a contradiction.

This proves the claim. It excludes unused centers and also inner
vertices across their own links. Indeed, tile the branches off the
path outwards. An offending inner vertex off the path is then a
center. On the path it must be some $u_j$ adjacent to $x_l$.
Use the shorter path ending at $B_{j-1}$. Tile its complement
with $v_j u_j x_l$, the paths $x_{i-1}u_iv_i$ for $j<i\le l$,
the tilings of $B_i-x_i$ for $j\le i\le l$, and all off-path
branches and unused copies of $P_3$. Now the center $u_j$ is adjacent to $x_{j-1}$,
again contradicting the claim.

The argument applies after each change of an attachment, so all
choices are independent. At completion no edge joins two nodes or
leads from a node to a fixed part or an
unused $P_3$. When there is no link, connectedness gives $S=V(F)$, hence also $U=V(F)$. The
description of the original partition follows from the definition of $U$.
\end{proof}

\section{Prescribing a terminal and the first bound}\label{sec:connected}

Both proofs use the following obstruction to prescribing a vertex in a tiling.
\begin{lemma}\label{lem:force}
Let $W$ be a subcubic graph tiled by $t$ copies of $P_3$. Suppose $w$ cannot
be prescribed in a dominating set of $W$ of size at most $t$.
Then its path has the form $wzu$ with center $z$. Select $w$
and complete a tree from $u$ in $W-\{w,z\}$, allowing a prescribed
initial tree as in Section~\ref{sec:growth}. No node vertex
is adjacent to $w$. Under the basic count, with the same restriction on
repeated neighbors also at $z$, the node vertices have at least
two missing incidences in $W$, that is,
$\sum_{v}(3-\deg_W(v))\ge2$, where $v$ runs over the node vertices.
\end{lemma}
\begin{proof}
The centers of the paths dominate $W$, so $w$ is an end. Since $w$
covers $z$, the remaining graph needs more than $t-1$ vertices.
Thus the tree construction applies, and a node neighbor of $w$
could be exposed, a contradiction. Apart from the missing
incidences, all final slots lead to $z$, including $uz$.
Of three slots at most one goes to $z$, and of four or more
at most two do.
\end{proof}

In particular, if a chosen vertex outside $W$ covers a node vertex,
we may root the tree there and expose that vertex. Together with $w$
and the centers of the unused paths this requires only $t$ vertices in $W$.

In a cubic graph $G$ the ends of the cut edges in a shore $H$
are its \emph{terminals}, counted with multiplicity. We identify
a shore with the subgraph it induces.

\begin{lemma}\label{lem:twins}
Let $H$ be a tileable shore of order $3a$ of a three-edge cut in
a cubic graph $G$. Suppose every critical block in $H$ has at
least three cut edges in $G$ and, if it has three, no two go
to a common vertex of $H$ outside the block.

At least one terminal can be prescribed in a dominating set
of $H$ of size $a$. If the terminals $q,r$ of two cut edges
cannot be prescribed individually, all three terminals are
distinct and the third terminal $x$ can be prescribed. Moreover, writing $N_H(q)=\{s,t\}$, there is a
critical block $P$ containing $r$ with precisely three cut edges,
one leaving $H$ at $r$ and one to each of $s,t$. The remaining
neighbors $m_1,m_2$ of $s,t$, respectively, are distinct and lie outside
$P\cup\{q,x\}$. If $n(P)=3c+1>1$, then $c-1$ vertices of $P$ cannot
dominate all its nonterminals.
\end{lemma}

\begin{proof}
Suppose the prescriptions at two cut edges fail. If a terminal is repeated,
it occurs on one of the two specified
edges, so take it as $q$. Otherwise take either forbidden terminal
as $q$. Write its path as $qtv$ and apply Lemma~\ref{lem:force}.
No incidence at $q$ enters the count. Thus $q$ has
only one cut edge, the terminals are distinct and $r,x$ are
node vertices of the completed tree $T$. The only other slots
lead to $t$, including $vt$. If $T$ has a link, it has exactly
four slots, two leading to $t$.

Let $d$ be the parameter of $T$ and let $W=H-(T\cup\{q,t\})$,
tiled by $a-d-1$ copies of $P_3$. Withdraw $q$. With $d+1$ selections
in $T$ we can prescribe $r$ and a node neighbor of $t$.
We may also prescribe any one port, with at most one exception.
Indeed, by Section~\ref{sec:far}(ii) its near side can be taken
to be one three-slot block. At least one neighbor of $t$ lies
on the far side. Unless the near block contains $r$, part~\textup{(i)}
of that section gives the three prescriptions. At most one port
is attached to the block containing $r$ if it occurs as such a near side.

Let $s$ be the other neighbor of $q$ in $H$. Suppose $s\in W$.
If we can prescribe $s$ in $W$ at the tiling cost, this covers $q$ and
gives the forbidden prescription of $r$ in $H$. Otherwise apply
Lemma~\ref{lem:force} at $s$ in $W$. Neither of the two missing incidences
it guarantees at node vertices can be the incidence of $sq$ at $s$.

Every edge from $W$ to $T$ ends at a port. Indeed, completion excludes
node vertices, and an inner vertex with a neighbor in $W$ has room for
only one node neighbor. If $T$ has a link, both neighbors of $t$ other
than $q$ are in $T$, and at most one edge from $W$ can lead to the
exceptional port. If $T$ has no link, at most one edge from $W$ can
lead to $t$, since $t$ is adjacent to $q$ and $v$. As $r,x\in T$, no
edge from $W$ leaves $H$. Thus at least one of the two missing incidences
leads to a port we can prescribe together with $r$ and a node neighbor
of $t$. Expose its neighbor in the tree grown in $W$. This gives a
prescription of $s$ with help from $T$, again a contradiction.
Hence $s\in T$. It cannot be a node vertex since it is adjacent to $q$,
so it is a port. It must be the exceptional one, since otherwise
we could prescribe it to cover $q$.

Separate the three-slot block $P$ containing $r$ by writing its link as $P,s,m_1,T_0$ with
$T_0$ the remaining nonempty tree. Some node vertex $m_2$ of $T_0$ is adjacent to $t$, so $m_1\ne m_2$.
Choose $p\in P$ adjacent to $s$. Retile as in Figure~\ref{fig:twins} with the path $qsp$,
a tiling of $P-p$, and a tiling of $T_0$ with $m_1,t$ as leaves.
Select $q$, remove $q,s$ and repeat the argument with $P$ as the
prescribed initial tree. The new tiling permits this choice. Write
$T'$ for the resulting tree. As before, Lemma~\ref{lem:force} forces
both $r$ and $x$ to be node vertices of $T'$. Now $t$ is the exceptional
port and its three-slot block $P'$ contains $r$. Since mergers never
split $P$, we have $P\subseteq P'$. The cut edge of $H$ at $r$ and the
edge $ps$ still leave $P'$. If $P\subsetneq P'$, at most one edge could
join $P$ to $P'-P$, impossible in a connected bridgeless block. Thus
$P'=P$, and its three cut edges go outside $H$, to $s$ and to $t$.

In the first tree $x$ is a node vertex and $m_1$ is an inner vertex,
so $m_1\ne x$. In $T'$ the unique node neighbor of the port $t$ lies
in $P'=P$. Since $m_2\notin P$ is adjacent to $t$, it cannot be a node
vertex of $T'$. Hence $m_2\ne x$ as well. In particular, $x$ lies in
$T_0$ as a node vertex of the first tree.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fig]
\node[cluster,minimum width=2.45cm,minimum height=1.8cm] (P) at (0,0) {$P$};
\node[cluster,minimum width=2.45cm,minimum height=1.8cm] (T) at (8.1,0) {$T_0$};
\node[dot,label=right:$r$] (r) at (-1.225,0) {};
\draw (r)--(-2.25,0) node[left] {$G-H$};
\node[dot,label=above left:$p$] (p) at (1.225,-.58) {};
\node[dot] (z) at (1.225,.58) {};
\node[emptydot,label=above:$t$] (t) at (3.3,.58) {};
\node[emptydot,label=below:$s$] (s) at (3.3,-.58) {};
\node[dot,label=left:$q$] (q) at (3.3,0) {};
\node[dot,label=below right:$m_2$] (n) at (6.875,.58) {};
\node[dot,label=below:$m_1$] (m) at (5.24,-.58) {};
\node[emptydot] (m0) at (6.875,-.58) {};
\node[dot,label=left:$x$] (x) at (9.325,0) {};
\draw (t)--(q) (s)--(m)--(m0) (t)--(n) (x)--(10.35,0) node[right] {$G-H$};
\draw[choice] (q)--(s)--(p);
\draw[missing] (z)--(t);
\draw (q)--(4.07,0) node[right] {$G-H$};
\end{tikzpicture}
\caption{Retiling at a forbidden terminal $q$ in Lemma~\ref{lem:twins}. The new path $qsp$ lets $T_0$ take $m_1,t$ as leaves. Repeating the argument proves the dashed adjacency. Marks on each side represent incidences.}\label{fig:twins}
\end{figure}

Write $n(P)=3c+1$ and let $d_0$ be the parameter of $T_0$.
Prescribe $x,m_2$ in $T_0$ and select $s$ to cover $q,m_1,p$.
The centers of a tiling of $P-p$ complete this choice, since $m_2$
covers $t$. This costs $(d_0+1)+1+c=d+1$, so the centers
in $W$ give the required prescription of $x$.

Finally, if $c>0$ and $c-1$ vertices dominate the nonterminals of $P$,
add $r,s,t$ and expose $m_2$ in $T_0$, covered by $t$.
This costs $(c-1)+3+d_0=d+1$ and, with the centers in $W$,
prescribes $r$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Let $G$ be a $3$-edge-connected cubic graph of order $n$.
Take an optimal partition of $G$. If it has no small part, then $3\gamma(G)\le n$.
Otherwise distinguish one small part. We verify the hypotheses of
Lemma~\ref{lem:expand} for every singleton of every optimal partition.

Let $T$ be a completed tree grown from such a singleton. If $T$ exhausts
$G$, the partition consists of a singleton and $r$ copies of $P_3$, so $n=3r+1$
and $\gamma(G)=r+1$. Deleting any node vertex $z$ leaves a tiling.
Apply Lemma~\ref{lem:twins} to $H=G-z$. Every block in $H$ has
at least three cut edges. Adjoining a common neighbor in $H$
to a three-cut block would leave at most two cut edges, with
$z$ still outside. Thus some neighbor of $z$ can be prescribed
with $r$ selections in $H$, which also dominates $z$.
This contradicts $\gamma(G)=r+1$.

Hence $T$ is proper and has at least three final slots by the
basic count. All lead to leaves of the same claw. Since each leaf has at
most two neighbors outside the claw, at least two different leaves are met. Moreover, every
maximum far side retains at least two final slots by Section~\ref{sec:far}, so it also meets
a claw leaf.

Apply Lemma~\ref{lem:expand}. The resulting tree has no final slots.
If it had a link, every node, including the distinguished set $S$, would
be a proper subset of $V(G)$ and would have at least three slots.
For a node with three slots, adjoining a common inner neighbor of two slots
would leave at most two cut edges, with another node still outside.
The basic count would therefore give at least four final slots.
Thus there is no link. By the last assertion of the lemma,
$2h+b-s=1$. Thus $3\gamma(G)=n+1$ by~\eqref{eq:excess}, proving the bound.
\end{proof}

\Needspace{6\baselineskip}
\section{Bipartite graphs and two-edge cuts}\label{sec:two}

We turn to Theorem~\ref{thm:main}. We first refine the count of
Section~\ref{sec:moving} using the two colors of a bipartition.

\subsection{Counting slots by color}\label{sec:colors}
In a bipartite graph color a slot by the color of its vertex. In~\eqref{eq:merge} the erased
slots on each side have one color, with opposite colors on the two sides.

In an initial block the two color counts differ by a multiple of three, by degree summation.
Thus three slots are monochromatic and four split evenly. A merged group of four slots has
even counts of both colors. In fact, every merge forming it has output four. A contribution
of two from an initial block is monochromatic, and deleting two slots of one color from a
group with even color counts leaves this property unchanged.

\paragraph{Strong count.}
Suppose also that every three-slot block is a singleton and no two slots of an initial
four-slot block lead to the same inner vertex. Then only an initial singleton can contribute
two. Indeed, the first output of four must come from two singletons of opposite colors. Its
two remaining slots of each color are at the same vertex, so simplicity prevents their
simultaneous use at a later merge. Induction gives the assertion and shows that all other
merged groups have at least five slots.

\paragraph{Removing the slots to one vertex.}
From a group discard all slots leading to a vertex $z$ receiving
at most two. Apply the relevant restrictions on repeated neighbors
also to $z$. Under the basic count at least two slots remain.
If exactly two remain, they have the same color. Indeed, we
discarded one slot from three of one color or two of one color
from four with even color counts. Under the strong count the
two remaining slots must even be at the same singleton, since
a group with four slots cannot send two to $z$.

Likewise, a maximum far side retains at least two final slots.
If there are exactly two, both come from the side of the last
merge disjoint from the contracted near side (Section~\ref{sec:far}).
They therefore have the same color and, under the strong count,
lie at one singleton. The count after discarding slots also applies to
Lemma~\ref{lem:force} with $z$ the center of the path, putting
both missing incidences at $u$ in the strong equality case.

\paragraph{A test for Lemma~\ref{lem:expand}.}
Suppose a completed first tree satisfies the basic count,
including the restriction at claw leaves. Suppose at most two
final slots are missing incidences. If there are two, require
opposite colors, or distinct vertices under the strong count
with its restriction extended to claw leaves.
Then both conditions of Lemma~\ref{lem:expand} hold.
Indeed, if the tree meets at most one claw leaf, discard the
slots leading to it, if any. If a maximum far side meets no claw leaf, consider the
remaining slots on that side. In either case
only missing incidences remain, contradicting the preceding count.

\subsection{Two-edge cuts in a smallest counterexample}

Suppose that Theorem~\ref{thm:main} fails. Let $G$ be a counterexample of minimum order $n$
and put $k=\lfloor n/3\rfloor$. By additivity of $\gamma$ on components, $G$ is connected.
Denote the color classes by $X,Y$.

\begin{observation}\label{obs:cut}
In a cubic bipartite graph, if $p,q$ count the ends of $\partial U$ in $U\cap X,U\cap Y$, respectively, then
\[
                    p-q=3\bigl(|U\cap X|-|U\cap Y|\bigr).
\]
\end{observation}
Indeed, the internal edges cancel when we subtract the two degree sums. Hence $G$ has no
bridge. Cuts of sizes two, three and four have terminal color counts $(1,1),(3,0)$ and
$(2,2)$, respectively, up to symmetry. In a $3$-edge-connected graph a shore of a three-edge
cut is connected. If it has more than one vertex its terminals are distinct, since removing
a repeated terminal would leave a smaller cut. Contracting its complement to one vertex and
discarding loops therefore gives a simple cubic bipartite graph that is still
$3$-edge-connected, since every cut lifts to a cut of the original graph.

We now use the minimality of $G$. Every shore of a two-edge cut is connected and of even
order, and its terminals are of opposite colors.

\begin{lemma}\label{lem:twocut}
Let $H$ be a shore of a two-edge cut.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $n(H)=3a+1$, at least $a$ vertices are needed in $H$ even when both terminals are exempt from domination.
\item If $n(H)=3d+2$, the two terminals are adjacent.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), suppose $a-1$ vertices suffice. Select also the two opposite terminals $p,q$
outside $H$ and remove $H,p,q$, a total of $3(a+1)$ vertices. The remaining neighbors of
$p,q$ form two sets of opposite colors, each of size one or each of size two. Match the two
sets by new edges, minimizing duplications. If both matchings duplicate two edges, the four
vertices form a component of the remainder and hence exhaust it by connectedness. All four
are already covered.

Otherwise at most one added edge duplicates an existing edge. Replace that added edge, if
necessary, by a copy of $J=K_{3,3}-e$, joining the two vertices of degree two to its
respective ends. The result is a smaller simple cubic bipartite graph, since $n(H)\ge10$ by
parity and simplicity. At least two vertices must be chosen in $J$ even if its two
attachments are exempt, as each color has two vertices of degree three in $J$. Minimality
therefore gives a set in the remainder of size at most one third of its order, dominating
all vertices except possibly neighbors of $p,q$. Together with our $a+1$ vertices this
contradicts the choice of $G$.

For (ii), write $R=G-H$ and let the cut edges be $xp,yq$, with $x,y\in H$. Suppose $xy$ is
absent. Applying minimality to $H+xy$ yields $d$ vertices in $H$ that either dominate it or,
up to symmetry, prescribe $y$ and expose $x$. We have $n(H)\ge8$.

First suppose $n(H)>8$. In the domination case replace $H$ by the graph on eight vertices
obtained from $J$ by joining its two degree-two vertices to distinct new vertices and
joining these new vertices to one another. Connect the new vertices to $p,q$ in the
appropriate order. If $i$ of the two new vertices are selected, the replacement uses at
least $2+i$ vertices. Restoring $H$ with the given $d$ vertices and the corresponding $i$
terminals increases the size by at most $d-2=(n(H)-8)/3$.

In the case exposing $x$, replace $H$ and $p$ by the following nine vertices. Start with
$K_{2,3}$, join its three degree-two vertices to distinct new vertices $c_1,c_2,c_3$, and
join these to one further vertex $z$. Join the three missing incidences of $R-p$ to distinct
$c_i$. They are all of one color, and even if $pq$ was an edge the result is simple. The
nine vertices require at least three selections even with all $c_i$ exempt. Indeed, one
selection in $N[z]$ is necessary. A single remaining selection would have to dominate both
degree-three vertices of the $K_{2,3}$, hence belong to its class of size three. At most one
other member of this class could be covered. The new graph has order $n(R)+8$. Discard its
nine added vertices from a minimum dominating set and add $p$. This exposes at most $q$ in
$R$, so with the $d$ vertices in $H$ we use at most
\[
 d+\lfloor (n(R)+8)/3\rfloor-2=k.
\]
Both replacements give contradictions.

If $n(H)=8$, then $H+xy$ is $K_{4,4}$ minus a perfect matching. Label its missing edges
$u_iv_i$ and take $x=u_1$, $y=v_2$. The pair $u_3,v_3$ dominates $H$, and the pairs
$u_i,v_i$ for $i=1,2$ prescribe one terminal while exposing the other. If $pq$ is absent,
use minimality on $R+pq$ and choose the corresponding pair according to which vertex, if
any, loses domination on deleting $pq$. If $pq$ is present, the ten-vertex shore
$H\cup\{p,q\}$ violates (i), since only two vertices are needed when $p,q$ are exempt.
\end{proof}

\begin{corollary}\label{cor:coincide}
If a block has three cut edges in $G$ and at least two vertices outside, no two of these
edges have a common end outside.
\end{corollary}

\begin{proof}
This is immediate for a singleton. Otherwise the three terminals are distinct by the minimum
degree within the block. Adjoining a common neighbor gives a shore of order two modulo three of a
two-edge cut with nonadjacent terminals, contrary to Lemma~\ref{lem:twocut}(ii).
\end{proof}

In every application of Lemma~\ref{lem:twins} to $G$ it now
suffices to check that the critical blocks in $H$ have at least
three cut edges. Indeed, each such block misses a vertex of $H$
by its order, so Corollary~\ref{cor:coincide} applies.
Moreover, the block $P$ in the conclusion must be $\{r\}$.
Otherwise its three terminals are distinct by its internal
minimum degree. Contract its complement to one vertex.
By Observation~\ref{obs:cut} the resulting graph is simple,
cubic and bipartite. It is smaller and has order $3c+2$.
A dominating set of size at most $c$ must include the new
vertex by criticality, leaving at most $c-1$ selections for
the nonterminals of $P$, a contradiction. Thus $q,r$ have
the same two neighbors in $H$.

\Needspace{8\baselineskip}
\subsection{Ruling out critical blocks with two cut edges}
We need one replacement on six vertices. We will use it again in Section~\ref{sec:remainder}.
\begin{lemma}\label{lem:rewire}
Let a copy of $K_{2,3}$ have classes $\{\ell,r\}$ and $\{z_1,z_2,z_3\}$. Suppose the
neighbors $w_i$ of $z_i$ outside it are distinct, and put $N_i=N(w_i)-\{z_i\}$. Delete the
copy and $w_3$, and match $N_3=\{u,v\}$ to $w_1,w_2$ by edges $uw_1,vw_2$ without creating a
multiple edge. The resulting graph has a dominating set of size at most $k-2$. Every such
set contains $u,v$ and avoids $w_1,w_2$ and $N_1\cup N_2$.
\end{lemma}

\begin{proof}
Existence follows by minimality. Let $D$ be any such set and
undo the replacement. If $w_1\in D$, adding $w_3,z_2$ dominates
$G$, and similarly for $w_2$. Thus both are absent and $D$
still dominates every vertex outside the copy and the three
$w_i$. If $D$ covers all but at most one of the $w_i$, adding
$\ell$ and the corresponding $z_i$ (any $z_i$ if all are covered)
suffices. Yet if either $w_1$ or $w_2$ loses domination, its
matched neighbor in $D$ covers $w_3$. Hence both must lose
domination, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:critical}
No critical block in $G$ has exactly two cut edges.
\end{lemma}

\begin{proof}
Take a smallest such block $F$, of order $3a+1$, with cut edges $yp,xp'$ where $x,y\in F$.
Let $R=G-F$. The two neighbors $q,r$ of $y$ in $H=F-y$ cannot be prescribed with $a$
vertices in $H$. The graph $H$ is tileable and its critical blocks have at least three cut
edges by the choice of $F$. Lemma~\ref{lem:twins} gives distinct terminals $q,r,x$, with
$N(q)=N(r)=\{y,s,t\}$, and a solution in $F$ prescribing $x$ and exposing $y$. The reverse
prescription follows by symmetry. We can prescribe both with $a+1$ vertices by
Lemma~\ref{lem:block}. Consequently $R$ needs at least $k-a$ vertices even with $p,p'$
exempt. If $p'$ is prescribed and $p$ exempt, at least $k-a+1$ are needed, by prescribing
$y$ and exposing $x$ in $F$.

Let $m_1,m_2$ be the third neighbors of $s,t$. By Lemma~\ref{lem:twins}
the vertices $m_1,m_2,x$ are pairwise distinct.
Suppose $N(m_1)-\{s\}\ne N(m_2)-\{t\}$. Join a vertex in $(N(m_1)-\{s\})-N(m_2)$ to $m_2$,
and join the other neighbor of $m_1$ apart from $s$ to $p$. Both lie in $F$ and neither is adjacent to
$p$. Apply Lemma~\ref{lem:rewire} to the copy on $q,r,y,s,t$ with $m_1$ deleted. The part of
the resulting dominating set in $F$ has size at most $a-2$ by the bound on $R$. Restore
$q,t$ as selected vertices. The vertex $m_1$ has both its remaining neighbors selected and $m_2$
is adjacent to $t$. Thus only $x$ might rely on a selection in $R$. If $p'$ was selected, the bound in
$F$ improves to $a-3$ before restoration, allowing us to add $x$. Otherwise $x$ was already
covered in $F$. Both cases contradict criticality.

Hence the two neighbor sets agree, say in $\{b,c\}\subseteq F$.
The vertex $x$ has the color of $m_1,m_2$, opposite to that of $b,c$. Put
\[
 C=F-\{q,r,y,s,t,m_1,m_2,b,c\}.
\]
This set contains $x$, has order $3(a-3)+1$ and has just three cut edges, namely $xp'$ and
one edge at each of $b,c$. It is connected since $G$ has no bridge. In a tiling of $F-b$,
the eight vertices outside $C$ have only one edge to $C$. Their number forces one path to
contain two of them and one vertex of $C$. Thus $C$ is tiled except for a singleton. If
$a-3$ vertices fail to dominate $C$, grow a tree from this singleton in $C$. Its critical
blocks satisfy the basic count by minimality of $F$ and Corollary~\ref{cor:coincide}. Three
slots exclude any link, so connectedness gives a single block equal to $C$. In either case
$a-3$ vertices suffice to expose $x$ in $C$. Adding $s,m_2$ gives $a-1$ vertices in $F$ with
only $x,y$ exempt, contrary to Lemma~\ref{lem:twocut}(i).
\end{proof}

\Needspace{8\baselineskip}

\subsection{The structure of a smallest counterexample}
\begin{proposition}\label{prop:structure}
The graph $G$ is $3$-edge-connected, $n(G)=3k+2$, $\gamma(G)=k+1$
and $G$ satisfies~\eqref{eq:leaf}.
\end{proposition}

\begin{proof}
For $F=G$ and all shores $F$ of two-edge cuts, we prove by induction
on $n(F)$ that if an optimal partition of $F$ has a small part, then
$3\gamma(F)-n(F)=1$ and $F$ satisfies~\eqref{eq:leaf}.
Distinguish any small part, fixing the others.

Consider any first tree of Lemma~\ref{lem:expand}. Each of its node blocks is critical. A
node block missing just one vertex of $G$ would require $F=G$ and the remaining vertex to be
a singleton adjacent to the block. Nor can a node block exhaust $G$. Otherwise $n(G)=3k+1$
and deleting any vertex leaves a tiling in which none of its three neighbors could be
prescribed with $k$ selections, contrary to Lemmas~\ref{lem:critical} and~\ref{lem:twins}.
Thus the basic count applies by Lemma~\ref{lem:critical} and Corollary~\ref{cor:coincide}.

A first tree has at most two missing incidences at node vertices,
of opposite colors if there are two. The test in Section~\ref{sec:colors}
applies by Corollary~\ref{cor:coincide}. This argument applies to every
partition and prescribed initial tree in Lemma~\ref{lem:expand}.

In the second tree, suppose an ordinary node $D=B_l$ in
\eqref{eq:secondpath} has two cut edges. By
Lemmas~\ref{lem:twocut} and~\ref{lem:critical},
$3\gamma(D)=n(D)-1$. Induction and~\eqref{eq:excess}
give a partition of $D$ into a claw $\sigma$ and copies of $P_3$.
Tile the complement of the path in $U$ as before. Along the
path keep $p$ as a singleton, use $x_{i-1}u_iv_i$ for
$1\le i\le l$, tile $B_i-x_i$ for $1\le i<l$ and take the
new partition of $D$. This preserves optimality. As in
Lemma~\ref{lem:expand}, the backward rule excludes a prescription
in each earlier block and gives a chain ending at $v_l$.

Let $y\in D$ be adjacent to $v_l$. It cannot be the claw center.
If it is a claw leaf, use $y$ as
$x_l$ to enlarge $S$ as before. Otherwise $y$ cannot be
prescribed at the tiling cost in $D-V(\sigma)$, since it would
cover $v_l$ and save $p$ by the backward rule. Apply Lemma~\ref{lem:force}
there, writing $ywb$ for the path containing $y$. The critical blocks
satisfy the basic count, including the restriction at $w$,
by Lemma~\ref{lem:critical} and Corollary~\ref{cor:coincide}.
The tree from $b$ meets $\sigma$, since $yv_l$ uses one cut edge of $D$ and
$y$ is no longer in the tree. Thus at most one missing incidence
at a node vertex can leave $D$, whereas the lemma gives at least two.
Choose a node with a vertex adjacent to a leaf $z$ of $\sigma$.
Write $C_0,\ldots,C_j$ for the node blocks on the path from the block
containing $b$ to that node, and $u'_i,v'_i$ for the inner vertices
in order between $C_{i-1}$ and $C_i$. Extend the chain ending at $v_l$
by the groups
\[
 (y,w,C_0),\ (u'_1,v'_1,C_1),\ldots,(u'_j,v'_j,C_j).
\]
For $j=0$ only the first group is needed. The extended chain is followed
by $z$. Tile the branches off this path outwards and retain the unused
paths. As in Lemma~\ref{lem:expand}, dropping $x_0$ and appending $z$
tiles the shifted chain, while $\sigma-z$ is a $P_3$. This again
enlarges $S$, a contradiction.

All ordinary nodes therefore satisfy the basic count. If there is a link, the distinguished node $S$ starts
with at least two slots, of opposite colors in case of equality. It contributes at least one
at its first merge. Every group missing $S$ contributes at least two, so every merged group
containing $S$ has at least three slots and always contributes at least one. This is
impossible because at the end there are at most two missing incidences of $F$.
Lemma~\ref{lem:expand} now completes the induction.

For $G$, equation~\eqref{eq:excess} forces a small part, so
$3\gamma(G)=n+1$. If a two-edge cut had both shores of order one
modulo three, neither would have a small part in an optimal partition.
Dominating them separately would suffice. Thus one shore $F$ has
order $3a$ and the other has order $3b+2$. The terminals $p,q$ of the latter
are adjacent by Lemma~\ref{lem:twocut}(ii), and deleting them from that shore gives another
shore $F'$ of order $3b$.

In any shore of order $3a$ of a two-edge cut, $a$ selections suffice to prescribe either
terminal. Indeed, there are no small parts in an optimal partition.
If fewer than $a$ selections suffice we may add the terminal, and in case of
equality there is a tiling. Lemma~\ref{lem:force} applies because only one missing incidence
remains away from the prescribed terminal. Prescribe the neighbor of $p$ in $F$ and the
neighbor of $q$ in $F'$. This dominates $G$ with $a+b=k$ vertices, a contradiction.
\end{proof}

\section{Domination across a three-edge cut}\label{sec:cuts}

\subsection{Deleting an edge or a vertex}\label{sec:deletion}

Let $K$ be any $3$-edge-connected cubic bipartite graph. Write $F=K-e$
or $F=K-v$, and call the vertices of degree two in $F$ its
\emph{terminals}. In either case $F$ is connected.

Suppose an optimal partition of $F$
has a small part. Distinguish one such part in Lemma~\ref{lem:expand}
and fix the others. For $F=K-e$ assume $n(F)\not\equiv1\pmod3$.
For $F=K-v$ assume that the node blocks of each first tree
together contain at most one terminal, or at most two if the
strong count holds for that tree also at claw leaves. We claim that
\begin{equation}\label{eq:delexpand}
 3\gamma(F)-n(F)=1\qquad\text{and}\qquad F\text{ satisfies }\eqref{eq:leaf}.
\end{equation}

No first-tree node block exhausts $F$, by its order in the edge
case and the terminal restriction in the vertex case. The basic count
applies in $K$, also for edges to a claw leaf. Indeed, adjoining a leaf
with two neighbors in a three-slot block would leave a cut of size at most
two with the claw center outside. If two incidences are missing at node vertices they have opposite
colors for $K-e$ and occur at distinct terminals under the strong
count for $K-v$. Thus the test in Section~\ref{sec:colors} applies. A link in the
second tree would require at least four final slots by the basic count,
whereas only the two or three missing incidences are available.
Lemma~\ref{lem:expand} gives~\eqref{eq:delexpand}.

\begin{lemma}\label{lem:vertex}
Let $F=K-v$. The following statements hold also for any
nonsingleton shore $F$ of a three-edge cut in $G$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $n(F)=3b$, then $\gamma(F)\le b$. If $b-1$ vertices
cannot expose any terminal, then $F$ is tileable.
\item If $n(F)=3a+2$, then $a+1$ vertices suffice to dominate
$F$ and prescribe any one terminal. If any two terminals are
exempt from domination, $a$ vertices suffice.
\end{enumerate}
\end{lemma}

\begin{proof}
For a shore of $G$, contracting the opposite shore to $v$
gives the required $K$ by Observation~\ref{obs:cut}.

For (i), $n(F)=3b$ excludes~\eqref{eq:delexpand}. Among optimal
partitions maximize the number of terminal singletons. If any
small part is not a terminal singleton, distinguish it and fix
all other small parts. No first tree in Lemma~\ref{lem:expand}
can have a terminal in a node block, since rerooting there would
increase our maximum. Hence~\eqref{eq:delexpand} holds, a contradiction.
Thus the only small parts are terminal singletons. There are at most
two, since fixing two of three leaves at most one terminal available
to any first tree.

If $h=2$, grow the two trees simultaneously. Each has at
most two missing incidences and one has at most one. Hence
each meets a claw and one meets at least two leaves by Section~\ref{sec:colors}.
If they meet a common leaf, select it and the claw center,
exposing its attachment in each tree. If they meet the same
claw in disjoint sets of leaves, one meets a single leaf and
the other meets the remaining two. Select the single leaf,
expose its attachment in the first tree and prescribe attachments
of the other two leaves in the second. Either choice saves one vertex.
Thus $s\ge2$.

Hence $3(\gamma(F)-b)=2h-s\le2$, so $\gamma(F)\le b$. If $b-1$
vertices cannot expose any terminal, equality holds and no singleton
can occur, since it could be discarded. Thus $s=0$ as well and $F$ is tileable.

For (ii), let $N_K(v)=\{w,x,y\}$ and $H=K-vx$. Since $n(H)=3(a+1)$,
\eqref{eq:delexpand} rules out small parts in an optimal partition of $H$.
By~\eqref{eq:excess}, $\gamma(H)\le a+1$, with equality only for a tiling.
We can prescribe $w$ or $v$ within this bound. In the strict case add
the desired vertex. At equality apply Lemma~\ref{lem:force}, since the
two missing incidences have opposite colors.

To prescribe $w$ in $F$, prescribe it in $H$ and replace $v$ by $y$
if $v$ was selected. Only $w,y$ could have depended on $v$, and $w$
is already selected. To exempt $w,y$ instead, prescribe $v$ in $H$
and discard it. This leaves at most $a$ vertices. The labels were arbitrary.
\end{proof}

\subsection{Completing a partial dominating set}\label{sec:completion}
Let $L$ be an induced subgraph of $G$ with $\gamma(L)>b$.
Let $J\subseteq L$ contain every vertex of $L$ with a neighbor
outside $L$. Suppose $W=L-V(J)$ is tiled by $t$ copies of $P_3$, leaving
at most $b-t$ choices for $J$. Every edge leaving $W$ leads to $J$.
Count the ends in $V(J)$ of edges in $E(L)\setminus E(J)$ as \emph{unused
incidences}, counting both ends when applicable. For $L=G$ we call
a vertex of degree two in $J$ a \emph{port} of $J$. In the subgraph
retaining the link edges and all their attachments, this agrees for
inner vertices with the definition in Section~\ref{sec:far}.

With at most $b-t$ vertices in $J$, call $p$ \emph{exposable} if it can be
exposed, and distinct $p,q$ \emph{compatible} if we can expose
one while prescribing the other, in at least one direction.
Compatibility is tested separately for each pair. The choices witnessing
compatibility of $p$ with different vertices may differ.

\begin{lemma}\label{lem:port}
Let $p$ be exposable and take an unused edge $pu$ of $L$. Among the other unused incidences
count as exceptions those at $p$ or at vertices incompatible with $p$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $u\in V(J)$, its incidence on $pu$ is an exception.
\item If $u\in W$, there are at least two exceptions, of the same color if there are exactly two. Under the strong count of Section~\ref{sec:colors}, in the equality case the path containing $u$ has the form $uyz$, and $z$ is incident with both exceptional edges, whose ends in $J$ have the color of $p$.
\end{enumerate}
\end{lemma}
\begin{proof}
If an omitted edge joins two compatible vertices, restore it and take the centers of the $t$ paths in $W$ to complete domination. Otherwise suppose $u\in W$. We cannot prescribe $u$
in $W$ with $t$ vertices. Apply Lemma~\ref{lem:force} to $uyz$, growing from $z$. A missing
incidence at a node vertex cannot lead to a vertex $q$ compatible with $p$. If we expose $p$
and prescribe $q$, select $u$ and expose the node vertex covered by $q$. In the reverse
direction prescribe $p$ and expose $q$. Omit $u$, now covered by $p$, and use the freed
selection to give the tree two leaves representing $y$ and $q$, attached at $z$ and at the
node vertex. This covers both. Thus every missing incidence counted
in Lemma~\ref{lem:force} gives a distinct exception. In the strong
equality case both edges leave $z$. Since $z$ has the color of $u$,
their ends in $J$ have the color of $p$.
\end{proof}

For $L=G$ and $b=k$, call an exposable port $p$ \emph{admissible} if
$J$ has minimum degree two and at most one other port of each color is
incompatible with $p$. Any such port of the opposite color must already
be adjacent to $p$ in $J$. We extend this definition to an exposable
vertex $p$ of degree one if every other vertex has degree at least two,
no port of its own color is incompatible with $p$, and the same condition
on the opposite color holds.

\emph{There is no admissible port.} Indeed, simplicity rules out
Lemma~\ref{lem:port}(i). Among the other unused incidences there is
at most one exception of each color, counting the second incidence
at $p$ when $p$ has degree one. This contradicts Lemma~\ref{lem:port}(ii).

\begin{proposition}\label{prop:cut}
Suppose a three-edge cut of $G$ has shores $B,F$ of orders $3a+2,3b$, respectively, with cut
edges $p_ix_i$ for $1\le i\le3$, $p_i\in B$. Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\gamma(B)=a+1$ and $\gamma(F)=b$.
\item $F$ is tileable. Even with one terminal exempt it needs $b$ selections, and no dominating set of size $b$ contains two terminals.
\item With at most $a$ choices in $B$, no two terminals are compatible. If $p_i$ is exposable, $x_i$ cannot be prescribed in $F$ with $b$ selections. At least one $p_i$ is not exposable.
\end{enumerate}
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:vertex} to each shore after contracting its complement. Any improvement
in the two upper bounds would dominate $G$ within $a+b=k$. A saving with $x_i$ exempt could
be paired with a prescription of $p_i$ in $B$, and two prescribed terminals of $F$ would
allow two exemptions in $B$. This proves (i) and (ii). Two compatible terminals would give
an admissible port in $J=B$. Finally a prescription of $x_i$ covers an exposed $p_i$, and
Lemma~\ref{lem:twins} ensures at least one prescription in $F$.
\end{proof}

\section{Finding a three-edge cut}\label{sec:local}

Let $M$ be either $V(G)$ or a shore of a $3$-edge cut with
$|M|\equiv 2\pmod 3$. For the local results in $M$ we assume that
\begin{equation}\label{eq:minimal}
 U\subsetneq M,\quad |\partial U|=3
 \quad\Longrightarrow\quad |U|\not\equiv 2\pmod 3.
\end{equation}
In particular, a copy of $K_{2,3}$ in $M$ must exhaust $M$.
We first justify the strong count under this hypothesis.
The marking argument in Section~\ref{sec:choices} will also
give a substitute for it in Section~\ref{sec:remainder}.
In Proposition~\ref{prop:exist} we take $M=V(G)$ under the contrary assumption that no three-edge cut has a shore
of order two modulo three.

\Needspace{8\baselineskip}
\subsection{Squares and terminals}

\begin{lemma}\label{lem:square}
Let $B\subseteq M$ be a critical block with at least two vertices
of $G$ outside it.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $|\partial B|=3$, then $B$ is a singleton.
\item Suppose that $|\partial B|=4$ and that $xyx'y'x$ is a
$4$-cycle in $B$ on which $x$ is the only terminal of $B$.
Then the neighbor of $x'$ off the cycle is a terminal of $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), let $B$ be a smallest counterexample. We show that
no terminal of $B$ lies on a square. The argument also proves
(ii) once (i) is known. In each application every proper
critical subblock with three cut edges is a singleton.
A four-slot block inside $B$ cannot send two edges to a common
vertex of $B$ outside the block. Adjoining that vertex would
give a set of order two modulo three with at most three cut edges,
contrary to $3$-edge-connectivity or~\eqref{eq:minimal},
since $B\subsetneq M$.

Suppose that $C=xyx'y'x$ is a square with $x$ a terminal,
and in (ii) suppose the conclusion fails.
Neither $y$ nor $y'$ is a terminal, by color in (i) and by
hypothesis in (ii). In a tiling of $B-x'$ both must be leaves,
since a center would dominate $x'$. As they are the only
neighbors of $x$ in $B$, the path $yxy'$ is forced.
Thus $B-V(C)$ is tileable.

If $x'$ has a neighbor $q$ in $B-V(C)$, delete $x'q$.
The graph remains connected since $B$ is bridgeless, and $q$
when present is not a terminal. Grow a tree with $C$ as its
initial node. The node block containing $C$ must still be $C$.
Indeed, let $z,z'$ be the respective neighbors of $y,y'$ off $C$.
They are distinct since otherwise $C$ and $z$ give a copy of
$K_{2,3}$ in $B$. A larger node block $P$ containing $C$ would
contain both $z,z'$ since it has no bridge. In a tiling of
$P-z$ using the retained edges, only $y'z'$ can carry a $P_3$
out of $C$. That path uses exactly one vertex of $C$, since $4\equiv1\pmod3$ and the
other vertices of $C$ are tiled internally. The path $xyx'$
then dominates $z$ from its center, contradicting criticality.

The completed tree has a link by connectivity. The strong count
applies. The final slots come from $\partial B$ and possibly
the ends of $x'q$, so there are at most six, at distinct vertices.
Follow the group containing $C$. It starts with four slots and
gains $(2-i)+(c-2)$ at each merge, where $i$ of its slots are
used and the other side contributes $c$. At the last merge
$c\ge3$ since the final slots are at distinct vertices.

By completion, $z$ and $z'$ are inner vertices of links. Since $z\ne z'$,
the first merge uses just one of them and cannot be last. Thus its incoming contribution must be two,
from a singleton. Its two slots have color opposite to the
other slot of $C$ leading to a link, so the second merge again uses
only one slot on our side. Even if this merge is the last,
we obtain at least $4+1+1+1=7$ slots, a contradiction.

It remains to finish (i). Let $x,b_1,b_2\in X$ be the terminals
of $B$, and let $t,r$ be the neighbors of $x$ in $B$.
In a tiling of $B-x$ both $t,r$ are leaves by criticality.
Write $tuv$ for the path containing $t$. Select $t$ and grow
a tree from $v$ in $B-\{x,t,u\}$. Its nodes are critical and
avoid $N(t)$, as a saving or exposure there would dominate $B$
within its parameter. The possible remaining slots are at
$b_1,b_2$, at $r$ toward $x$, and at most two toward $u$.
They occur at distinct vertices since $ru$ would give a square
through $x$. Thus there is just one node, since a last merge would
contribute at least three on each side. Three slots would
be at a singleton and five would have color counts two and
three, both impossible. Thus there are four, two at $b_1,b_2$
and one toward each of $x,u$ by the ban on double attachment.
The remainder of $B$ after removing this block and $x,t,u$
contains the third neighbor of $t$, yet has at most two cut
edges in $G$, one to $t$ and one to $u$. This proves (i)
and completes the proof of (ii).
\end{proof}

Thus the strong count is available for critical node blocks in
$M$ whenever their complements in $G$ have at least two vertices
and adjoining a common neighbor to a block with four cut edges
still gives a proper subset of $M$.

\subsection{Pairs of slots and prescribed vertices}

Call the slots used on each side of a merge its \emph{inputs}
and those contributed by it its \emph{outputs}. A pair \emph{splits off}
if one side of some last merge contributes precisely that pair.
If both slots persist, we can still merge that side last, since
no later link uses an attachment in it. Conversely, a group
attached entirely to one side of a split can be merged into that
side first.

A singleton with two remaining slots in a merged group can be
merged last. It has only one incident link, whose inner vertex
next to it is a port, since reattaching that end elsewhere would
isolate the singleton.

\begin{lemma}\label{lem:near}
Mark two of the $t$ remaining slots under the basic count,
where $4\le t\le6$. The maximum far side of every port meets
the marked pair in each of the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The marks lead to a common vertex $z$. For $t=4$ assume
that no three-slot block sends two edges to $z$. For $t=5,6$
assume the strong count throughout, including at $z$, and for $t=6$ assume in
addition that no singleton carries two unmarked slots.
\item $t\le5$ and every pair that splits off contains exactly
one mark.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose both marks are on the near side and contract it first.
If it has $s$ slots and the opposite side at the last merge
contributes $c$, then $t\ge s+c-1$. Indeed, the first merge
involving the near side uses one of its slots. If this is not
the last merge, the first increases the count by at least one
and the last by at least $c-2$. If $s=3$, the two marks
themselves split off, since the only other slot goes to the port.

In (i) this excludes $s=3$. For $t\ge5$ also $s\ne4$, since
neither a four-slot block nor two opposite singletons can supply
both marks. Now $c\ge2$, and $c\ge3$ when $t=6$ since the
opposite side has no mark. In (ii) $s\ge4$ and $c\ge3$.
Both cases contradict the bound.
\end{proof}

For $t=5$ the hypothesis in (ii) holds under the strong count
if the marked slots are at distinct vertices and the three
unmarked slots are at distinct vertices. Another useful case
under the basic count is a group with four slots of one color
partitioned into two pairs and a fifth slot of the other color.
If neither pair splits off, every pair splitting off takes one
slot from each, by monochromaticity. Hence every maximum far
side meets both pairs.

Whenever two pairs meet the maximum far side of a given port,
Section~\ref{sec:far}(i) lets us prescribe the port and a vertex
from each pair with one selection more than the parameter.

\begin{lemma}\label{lem:prescribe}
Let $P\subseteq M$ be an induced critical block of parameter
$d$ with at least four cut edges. Given distinct terminals
$b,c'$ of $P$, we can prescribe $b$ and dominate $c'$ and
all nonterminals with $d$ selections, unless $P$ is a square
and $b,c'$ are opposite.
\end{lemma}

\begin{proof}
Suppose we cannot do so, and let $N_P(b)=\{x,y\}$.
For $a$ take $x$ or $y$, or any terminal other than $b,c'$.
In a tiling of $P-a$ the path containing $b$ has the form
$buv$ with $b$ a leaf, since otherwise the centers suffice.
Choose $b$ and grow a tree $T$ of parameter $e$ from $v$ in
$P-\{a,b,u\}$. No node vertex is adjacent to $b$ or is a terminal other
than $c'$, since it could be exposed. The strong count applies
also at $a,u$ since $P\subsetneq M$. The only remaining slots
are at most two to each of $a,u$ and possibly one at $c'$.
Four are impossible, since neither a four-slot block nor two
opposite singletons can send two edges to either vertex.
With three, $T$ is the singleton $c'$ adjacent to $a,u$.
With five, both attachment pairs occur and $c'$ is a node vertex.

First take $a=y$, so $u=x$. We claim that $x,y$ have a common
neighbor $z\ne b$ which is either $c'$ or a nonterminal of $P$.
With three slots take $z=c'$. With five, $T$ cannot be a single
block, since then $T$ together with $b,x,y$ exhausts $P$ by
connectivity, leaving only the terminals $b,c'$. A singleton contributes
two slots at a last merge. Unless it is adjacent to both $x$ and $y$, it is $c'$
and is adjacent to one of them. Remove it and its link. The other three
slots to $x,y$ have one color, so four-slot parity forces two
attachments of the opposite color to the removed link.
The remainder has color counts $3,2$, hence is merged.
A singleton contributing two slots there cannot supply both
new attachments to the same vertex, nor one new and one old
slot by color. It is therefore adjacent to both $x$ and $y$, proving the claim.

Now take any terminal $a\notin\{b,c'\}$. Suppose five slots
occur and say $u=x$. Both neighbors of $a$ are node vertices,
so $a\ne y$. Both neighbors of $x$ other than $b$ are also
node vertices, in particular $z$. Thus $y$ is adjacent to a node vertex
but cannot itself be one since it is adjacent to $b$. By completion it
is an inner vertex, and $yb$ makes it a port.
By Lemma~\ref{lem:near}(i) we can prescribe $y$ and an attachment
of each of $a,x$ while dominating $T$ with $e+1$ selections.
Withdraw $b$, now covered by $y$. Adding the $d-e-1$ outside
centers dominates $P$ with $d$ selections, a contradiction.

Thus every terminal other than $b,c'$ is adjacent to $c'$.
There are exactly two such terminals since $c'$ has degree two.
Taking each in turn as $a$ in the three-slot case forces the
other to be $u$, adjacent to $b$. This gives the exceptional square.
\end{proof}

\subsection{Choosing a marked slot}\label{sec:choices}

We give two ways to force the same restriction on a pair that
splits off. One uses the strong count. The other uses domination
and will apply in Section~\ref{sec:remainder} without~\eqref{eq:minimal}.

Use the basic count. Within a group retain the node-block edges,
the edges from node blocks to inner vertices and the paired
edges on links. A choice has \emph{cost} at most $j$ if its
size is at most the parameter plus $j$. Exempting a slot
exempts its vertex from domination, even if it carries other
slots. A \emph{saving} is a choice of cost at most $-1$ dominating
the group with all remaining slots exempt.

Mark any nonempty set of remaining slots. We can \emph{meet a mark} if
at cost at most zero we can choose a vertex carrying a mark and dominate
the group with the unmarked slots exempt. Here marks are placed on
incidences to indicate possible choices. A vertex carrying both kinds
of slots is exempt and may still be chosen.
At a merge the costs add, plus the number of inner vertices
chosen on the new link, minus one. A saving passes to the parent
by choosing the inner vertex next to the saving and exposing
an output on the opposite side.

\paragraph{An auxiliary vertex for all marks.}
Let $B$ be a nonsingleton critical node block of parameter $e$.
Write $D,U$ for the marked and unmarked terminals, respectively.
The slots lie at distinct vertices by bridgelessness. We claim that
\[
       |D|,|U|\ge2\quad\Longrightarrow\quad
       \text{we can meet a mark or save a vertex.}
\]
There is no restriction on the colors of the marks.

Fix $a\in U$. In $B-a$ join one new vertex $u$ to all of $D$,
obtaining $H$. We seek $e$ vertices dominating $H$ with
$U-\{a\}$ exempt. If they omit $u$, they meet a mark. If they
include $u$, discarding it gives a saving in $B$.

Suppose there is no such choice. Tile $B-a$ and grow a tree
in $H$ from $u$, taking each node block induced in $H$.
The arguments in Section~\ref{sec:growth} still apply. They
use only the tiling rules, and $u$ remains a node vertex.
In particular all inner vertices have degree at most three.
Count just the actual incidences at $u$, and use the usual
three at each other vertex. No node contains a vertex of
$U-\{a\}$, since we could expose it and add the outside centers.

For every nonempty $Z\subseteq V(B)$ we have
$3|Z|-2|E(B[Z])|\ge3$ by $3$-edge-connectivity of $G$,
even if some edges were omitted in $B$. Thus nodes not containing
$u$ satisfy the basic count. In particular, adjoining a common
inner neighbor to a three-slot node would violate this inequality.

The node containing $u$ has at least two slots, and if there
are just two they lead to distinct vertices. This is clear for
$\{u\}$. Otherwise write the node as $W\cup\{u\}$. Since $W\cap U=\emptyset$,
the only missing incidences in $B$ at vertices of $W$ are at $D\cap W$.
Thus its count is
\[
                 3|W|-2|E(B[W])|+|D|-2|D\cap W|=|\partial_B W|+|D\setminus W|\ge2
\]
by bridgelessness. Equality requires both edges of the cut
to have distinct ends outside $W$. Indeed, $U$ lies outside $W$
and $B$ has no cut vertex, being bridgeless and subcubic.

At its first merge this node therefore contributes at least
one slot and receives at least two. Subsequent merges cannot
decrease the count. Yet at completion every remaining slot
leads to $a$, which has degree two in $B$. This contradicts
both the count after a merge and the distinct ends in the
two-slot case without a merge.

For two marks and only one unmarked terminal, assume at least
two vertices of $G$ lie outside $B$. We have
$3=|\partial B|+2r$ where $r$ counts omitted internal
edges. Thus $r=0$ by $3$-edge-connectivity. Contracting the complement
gives a smaller cubic bipartite graph of order $3e+2$ by the color
count. By minimality it has a dominating set of size at most $e$,
containing the contracted vertex by criticality. Discarding it
gives a saving.

\begin{lemma}\label{lem:transfer}
Let $T$ be a group of critical node blocks under the basic
count, with at least two vertices of $G$ outside $T$. Suppose
some node block is not a singleton. If we mark one or two
remaining slots, we can meet a mark or save a vertex.
\end{lemma}

\begin{proof}
We use induction on $n(T)$. Suppose first that $T$ is a single block of
parameter $d$. Only the single mark, say at $b$, requires proof.
Let its two neighbors be $x,y$. In a tiling of $T-y$ the
vertex $b$ is a leaf of a path $bxv$. Suppose the mark cannot
be met. Choose $b$ and grow a tree $S$ of parameter $e$ from $v$
in $T-\{b,x,y\}$. The growth rules apply since a dominating
choice of at most $d-1$ vertices there would suffice together with $b$.
No node vertex has an original slot, even from an omitted
edge, since we could expose it. Thus all remaining slots of
$S$ go to $x,y$. There are four, two to each, since a three-slot
block cannot send two edges to one vertex. All four have one color.

There is no saving in $S$, since adding $x,y$ and the $d-e-1$
outside centers would dominate $T$ with at most $d$ selections.
If all nodes of $S$ were singletons, its four slots would
have both colors by Section~\ref{sec:colors}. Mark the two slots going to
$y$. By induction for the smaller group $S$, we can meet a mark
since $b,x,y$ lie outside $S$ and there is no saving. Adding $x$
and the outside centers now dominates $T$ with $d$ selections,
again contradicting criticality.

For a last merge $P,p,q,Q$, take $P$ to contain a nonsingleton
node. A saving in $P$ passes to $T$, so suppose there is none.
If $P$ contributes a mark, keep just its marked outputs as
marks in $P$. Meet one by induction and choose $p$. Expose an
unmarked output in $Q$, available since $Q$ contributes at
least two outputs and at most one is marked.

Otherwise mark the one or two inputs of $P$. Meet one by
induction, omit $p,q$ and prescribe an input and a marked
output in $Q$ at cost one. The chosen inputs dominate $p,q$,
and the total cost is at most zero in both cases.
\end{proof}

The local counts alone do not give this conclusion when all node
blocks are singletons. Consider a single link $xuvy$ between two
singletons, with two remaining slots at each of $x,y$. Mark one slot
at $x$. The parameter is one, so meeting the mark would require
choosing $x$ alone, leaving $v$ undominated. A saving would leave
both $u$ and $v$ undominated.

\begin{lemma}\label{lem:fourchoices}
Let $T$ be a merged group in $G$ with critical node blocks
under the basic count.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If four slots remain and there is no saving, one side of
every last merge is a singleton.
\item Mark exactly the slots of one color. Suppose there are one
or two unmarked slots, at distinct vertices. Assume either the
strong count or both of the following conditions. We cannot meet
a mark, and no choice of cost at most $-1$ dominates with only
marked slots exempt. Then every pair splitting off comes
from a singleton and at least three slots are marked.

Suppose further that at most six slots remain and that all are
at distinct vertices. Then exactly six remain, three from each
side of every last merge. In this six-slot case, for either side
$S$ of any last merge, if the opposite side has an unmarked
output, every pair splitting off in $S$ comes from a singleton.
\end{enumerate}
\end{lemma}

\begin{proof}
A nonsingleton side $P$ contributing two slots must contain
a nonsingleton node block, since otherwise the strong count
applies in $P$. Thus $P$ can meet a mark on any one or two
slots if it admits no saving, by Lemma~\ref{lem:transfer}.

For (i) both sides contribute two slots and neither admits a
saving. If both are nonsingletons, mark their respective inputs.
We can choose an input on each side and omit both
inner vertices, giving a saving.

For (ii) suppose an unmarked pair splits off.
Its side $P$ is a nonsingleton by distinctness, so the strong
count cannot hold.
Prescribe a mark and an input on the other side at cost one.
In $P$ take a saving and choose the adjacent inner vertex, or use
the preceding observation to choose an input and omit both inner vertices.
This meets a mark. Thus in either setting every pair splitting
off is marked, by monochromaticity. There are at least three
marks, since with only two both sides would contribute two slots.

Suppose now a nonsingleton $P$ contributes a pair. The opposite
side has both a mark and an unmarked slot. Choose the inner
vertex next to $P$. If $P$ admits a saving, expose a marked
output opposite, saving a vertex with only marked slots exempt.
Otherwise meet a mark on the two outputs of $P$ as above
and expose an unmarked output opposite. Both are impossible.

With all slots at distinct vertices no singleton can contribute
a pair. Thus each side contributes at least three, giving equality
if at most six slots remain. In this case it remains to prove
the last assertion without the strong count.
Let $S$ be a side with an unmarked output opposite. Mark in
$S$ just its marked final outputs. There are at least two, and
the opposite side has a mark as well. We cannot meet a mark
in $S$, or save a vertex there with only its marks and its
inputs exempt. Indeed, choose the inner vertex next to $S$
and expose, respectively, an unmarked or a marked output
opposite. In the second case every unmarked final output
in $S$ must still be dominated.

Suppose a nonsingleton $P$ contributes a pair at a last merge
$P,p,q,Q$ of $S$. At most one member of the pair is a final
output of the whole group, since otherwise the pair would
persist and could split off last there. Thus $Q$ has a mark.

If $P$ has no marked output, prescribe an input and a mark
in $Q$ at cost one. By Lemma~\ref{lem:transfer}, either take
a saving in $P$ and choose $p$, or meet an input in $P$ and
omit $p,q$. Both choices meet a mark in $S$ at cost zero.

Otherwise the pair consists of a mark and an input of $S$.
A saving in $P$, together with $p$ and an exposed mark in $Q$,
would give precisely the forbidden saving in $S$. Hence we
can meet the mark in $P$ by Lemma~\ref{lem:transfer}.
Choose $p$ and expose an unmarked output of $Q$. Such an
output exists, since otherwise $Q$ would contribute two
marks persisting as a pair in the whole group. Again we
meet a mark in $S$, a contradiction.
\end{proof}

\subsection{Six slots at distinct vertices}

We use both parts of the next lemma under the strong count.
Section~\ref{sec:remainder} uses only part~(a), under the
alternative domination hypothesis of Lemma~\ref{lem:fourchoices}(ii).

\begin{lemma}\label{lem:six}
Let $R$ be a group of parameter $d$ as in
Lemma~\ref{lem:fourchoices}(ii), with six slots at distinct
vertices and the four slots in $X$ marked. Label two of these
red and two blue, and label the remaining two slots in $Y$
by $v$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For any last link we can order the sides as $D,\lambda,\mu,E$
so that each side has three outputs and the following hold.
\begin{itemize}
\item $D$ has two inputs and exactly two outputs of the input
color. Call these the \emph{paired outputs}. The maximum far
side of every port in $D$ meets the input pair and the paired outputs.
\item $E$ has two $X$ outputs and a third output of its input
color. If initial, it has one input in $Y$. Otherwise it has
two inputs, one at a singleton $\beta$ carrying an output
(Figure~\ref{fig:six}). If all three outputs are in $X$, we can
take $\beta$ with the repeated label. For every port in $E$
its maximum far side contains an input and at least two outputs.
This side contains $\beta$ unless the port is next to it.
\end{itemize}
\item Under the strong count, if both sides are merged, $d+1$ vertices
suffice to dominate $R$ and select a vertex of each of the three
labels. We may also prescribe any one port.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a) Structure of the last merge.}
By Lemma~\ref{lem:fourchoices}(ii) each side contributes three
slots. We claim that every pair splitting off within a side $S$
consists of an input and an output. Two outputs would persist in $R$,
which has no such pair. Suppose a last merge of $S$ has sides $P,Q$,
where $P$ supplies both inputs of $S$. These go to a common vertex,
so $P$ is not a singleton and cannot have just three slots. It has
exactly four, two used in its link to $Q$ and two going to the last
link of $R$. By Lemma~\ref{lem:fourchoices}(ii), the side $W$ opposite
$S$ has no $Y$ output, since otherwise $P$ would have to be a singleton.
All attachments of the link to $W$ on this side are in $P$, so we may
merge $W$ with $P$ first, leaving $Q$ last. Now $Q$ carries both $Y$
outputs, while $P$ contributes a pair in the merge with $W$. Applying
Lemma~\ref{lem:fourchoices}(ii) to this order forces $P$ to be a
singleton, a contradiction.

Each side has four or five slots before the last merge.
A four-slot side must be initial, since its sole input cannot
meet two disjoint pairs. A merged side therefore has five slots,
and its own last merge splits off a monochromatic pair.
Thus every merged side has an output of its input color.
The same holds for an initial side by the color count in
Section~\ref{sec:colors}.

Let $j$ count the $X$ outputs on the side with $X$ inputs.
The side with $Y$ inputs then has $4-j$ outputs in $X$ and
$j-1$ in $Y$. Thus $2\le j\le3$. Call the side with exactly
two outputs of its input color $D$. A single input there would
give color counts $3,1$, impossible with four slots.
Table~\ref{tab:mergecolors} gives the resulting possibilities.
An initial $E$ must have one input, since with two the color
counts would differ by one or five.

\begin{table}[htbp]
\centering
\small
\caption{Last merges in Lemma~\ref{lem:six}(a). Inputs are listed
by color and outputs by their counts in $(X,Y)$.}\label{tab:mergecolors}
\begin{tabular*}{.84\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
& \multicolumn{2}{c}{Side $D$} & \multicolumn{2}{c}{Side $E$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$j$ & Inputs & Outputs & Inputs & Outputs\\
\midrule
$2$ & $X,X$ & $(2,1)$ & $Y$ or $Y,Y$ & $(2,1)$\\
$3$ & $Y,Y$ & $(1,2)$ & $X,X$ & $(3,0)$\\
\bottomrule
\end{tabular*}
\end{table}

\emph{Reduction to five slots.}
In $D$ the two inputs and the paired outputs form two pairs
of one color, neither of which splits off. The observation
after Lemma~\ref{lem:near} gives the assertion for $D$.
We reduce a merged $E$ to the same configuration.

Write $C$ for the input color of $E$. Since $D$ has a $Y$
output, every pair splitting off in $E$ comes from a singleton
by Lemma~\ref{lem:fourchoices}(ii). Delete such a singleton and
its link, replacing its input and output by the attachments
at the other end of the link. There are two attachments of
color opposite to $C$, since the remaining number of $C$-slots
is odd, excluding a four-slot remainder.

If $C=Y$, one $C$-slot remains and we make no further deletion.
If $C=X$, three remain, so the remainder is merged by its
color counts $3,2$. In this latter case take a pair splitting
off in the remainder. It cannot be the two attachments, since
restoring the deleted singleton to that part would split off
a nonsingleton in $E$. Nor can it be two outputs, which would
persist in $R$. By monochromaticity it cannot mix an attachment
with a slot of color $C$. It therefore consists of the other input and
an output. Restoring the deleted singleton on the opposite side
shows that this pair too comes from a singleton. Delete it as
well. Again there are two attachments by parity. Both
attachments of the first link remain, since this second
singleton supplied an original input and output.

In either case the remaining group has one $C$-slot and four
slots of the opposite color. These form two pairs, one for
each deleted link and, if only one was deleted, the two remaining
outputs. Neither pair splits off. Indeed, restore each singleton
on the side containing its attachments. A pair of outputs would
persist in $R$, and an attachment pair would give a nonsingleton
contributing two slots in $E$.

Thus for any port of the remaining group both pairs meet its
maximum far side. Reattach the deleted singletons on that side.
The resulting far side, hence also the maximum one, contains
an input and at least two outputs. The only other ports
are next to the deleted singletons, and only the adjacent
singleton is near such a port. Take the deleted singleton as
$\beta$ if there is just one. If there are two, at least one
carries the repeated label and can serve as $\beta$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fig,x=1cm,y=1cm]
\node[cluster,minimum width=1.7cm,minimum height=2.15cm] at (0,0) {$D$};
\node[cluster,minimum width=1.7cm,minimum height=2.15cm] at (9,0) {$K$};
\draw[missing,rounded corners=4pt] (4.16,-1.94) rectangle (10.15,1.56);
\node[fill=white] at (7.08,1.56) {$E$};
\foreach \i in {-.66,.66}{
 \draw (-1.96,\i)--(-.85,\i) node[dot] {};
 \draw (.85,\i) node[dot] {} --(2.18,0);
 \draw (6.78,-.47)--(8.15,\i) node[dot] {};
 \draw (9.85,\i) node[dot] {} --(10.96,\i);}
\draw (0,1.075) node[dot] {}--(0,1.98);
\draw (2.18,0)--(3.47,0)--(5.26,.79)--(5.26,-.47)--(6.78,-.47);
\draw (3.47,0)--(3.47,-1.62)--(9,-1.62)--(9,-1.075) node[dot] {};
\draw (5.26,.79)--(5.26,1.98);
\node[emptydot,label=above:$\lambda$] at (2.18,0) {};
\node[emptydot,label=above:$\mu$] at (3.47,0) {};
\node[dot,label=right:$\beta$] at (5.26,.79) {};
\node[emptydot,label=below:$r$] at (5.26,-.47) {};
\node[emptydot,label=below:$J_0$] at (6.78,-.47) {};
\end{tikzpicture}
\caption{The last link ends at $\beta$ or in the remainder $K$ of $E$.
The two rightmost outputs lie in $X$. Open dots denote inner vertices.
Here $K$ is obtained by deleting just $\beta$ and its link.}\label{fig:six}
\end{figure}

\Needspace{6\baselineskip}
\emph{(b) Selecting the three labels.}
Assume the strong count and that both sides are merged.
Neither inner vertex of the last link is a port.
Let $S$ be the side containing the prescribed port and $T$ the
other, taking either as $S$ if there is no prescription.
Use only far slots in $S$ if a port is prescribed. An input
is available. In $D$ a paired output remains available, and
in $E$ at least two outputs do. Hence at most one output
of each color is lost, and a sole available output in $S$
has the input color.

At a last merge of $T$ a pair splits off, since $T$ has five
slots. By the strong count and part~(a), a singleton supplies
this pair, an input and an output of some label $m$.
Choose this singleton. Each other label is still available, since it
occurs twice in one color. Each side offers a label other than
$m$, since at most one further output carries $m$ and a sole
available output in $S$ has color opposite to the chosen
singleton. Thus we can assign the other two labels to different sides.
Indeed, each occurs on at least one side and their union of available
sides has size two. Also take an available input in $S$.

On each side we have prescribed at most two node vertices,
including an input to cover the adjacent inner vertex.
By Lemma~\ref{lem:tree} and Section~\ref{sec:far}(i), the
parameter of each side plus one suffices, giving $d+1$ in total.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Existence of a shore of order two modulo three}\label{sec:exist}

The next construction requires a singleton. We find one by counting private neighbors.

\begin{lemma}\label{lem:optimal}
The graph $G$ has a partition into one singleton, one claw and copies of $P_3$.
\end{lemma}

\begin{proof}
If $x$ is a singleton in a minimum partition, then $F=G-x$ has
$\gamma(F)=k$ and no minimum dominating set of $F$ meets $N_G(x)$.
Thus no first tree in Lemma~\ref{lem:expand} can have a terminal
in a node block, since rerooting there would select it. A small
part in an optimal partition of $F$ would give~\eqref{eq:delexpand},
whereas $3k-n(F)=-1$. Hence $F$ has one claw and otherwise copies of $P_3$
by~\eqref{eq:excess}.

Suppose no minimum partition of $G$ has a singleton. Each member
of every minimum dominating set has at least two private vertices,
those having only that member in their closed neighborhood.
Otherwise delete the member and take the sole uncovered vertex
as a singleton.

By Proposition~\ref{prop:structure} and~\eqref{eq:leaf} we have a
partition into one edge and $k$ copies of $P_3$. Let $D$ be its set of centers.
Let $W,T$ be the isolated members of $D$ with one and two private
neighbors, respectively. These are the only possibilities since
private neighbors lie in the same part. Nonisolated members need
two private neighbors and have room for just two. Let $Q,R$ consist
of vertices outside $D$ with two and three neighbors in $D$, respectively.
Write $w=|W|$, $t=|T|$, $q=|Q|$ and $r=|R|$. Counting first
the vertices of $Q\cup R$ and then their edges to $D$ gives
\[
 q+r=(2|D|-1)-(2|D|-w)=w-1,\qquad 2q+3r=2w+t.
\]
Thus $w=t+q+3$.

For $x\in W$ let $a_x$ be its private neighbor. Replacing $x$ by
$a_x$ preserves domination. If $a_x$ is adjacent to a private neighbor of
$y\in D-\{x\}$, then $x,y$ are nonadjacent and of opposite colors.
Their closed neighborhoods are disjoint, so $y$ loses a private
vertex and gains none. Thus $y\in T$ and $a_x$ is adjacent to only one of
its two private neighbors.

For each $y\in T$ let $A_y,B_y$ consist of the indices $x$ for which
$a_x$ is adjacent to the first and second private neighbors of $y$, respectively.
These sets are disjoint and each has size at most two.
Each pair $x\in A_y$, $x'\in B_y$ has a common neighbor in $Q$.
Otherwise the two replacements preserve domination, since only a
vertex with exactly $x,x'$ as its neighbors in $D$ could lose
coverage. This would leave $y$ private only to itself. Each vertex of $Q$ witnesses at most one
unordered pair, which occurs for at most two choices of $y$ by the
degree of $a_x$. Hence $\sum_{y\in T}|A_y||B_y|\le 2q$.
The two neighbors of $a_x$ besides $x$ are counted above
or belong to $Q$, each member of $Q$ adjacent to at most one $a_x$.
Since $i+j\le2+ij/2$ for $0\le i,j\le2$,
\[
 2w\le q+\sum_{y\in T}(|A_y|+|B_y|)\le 2q+2t=2w-6.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:exist}
Some $3$-edge cut of $G$ has a shore of order congruent to $2$
modulo $3$.
\end{proposition}

\begin{proof}
Suppose otherwise. We may take $M=V(G)$ in~\eqref{eq:minimal}.
In particular $G$ contains no $K_{2,3}$. Also, a block with
five cut edges cannot send its four edges of one color in pairs
to two vertices. Adjoining those vertices would give a set of
order divisible by three with at most three cut edges. Its
complement would be nonempty and have order two modulo three.

\medskip
\noindent\textit{The tree at a claw.}
Take any partition as in Lemma~\ref{lem:optimal}, with claw $\tau$
centered at $c\in X$. It is optimal by Proposition~\ref{prop:structure}
and~\eqref{eq:excess}. Grow a tree $T$ of parameter $a$
from the singleton. Its $t$ remaining slots are all in $X$ and
go to leaves of $\tau$. With one node, $t$ is divisible by
three, and $t=3$ would give a singleton adjacent to the three
leaves, creating a $K_{2,3}$. With several nodes, four slots
would have two of each color by the strong count. Thus
$5\le t\le 6$.

On $T\cup V(\tau)$ let $J$ contain just the edges within node
blocks, the pairs of inner vertices, their edges to node blocks,
the claw edges and the $t$ attachments. As $n(J)=3a+5$,
$G-V(J)$ is tiled by $k-a-1$ paths. Thus in Lemma~\ref{lem:port}
we may choose $a+1$ vertices in $J$. All vertices of $J$ have
degree at least two. Its ports are the tree ports and, if $t=5$,
the unique claw leaf with only one attachment.

Any group with several nodes and five or six remaining slots
of just one color has a singleton supplying two of them.
Indeed, this holds if a side in the last merge contributes
two. Otherwise each contributes three. The side using inputs
of the opposite color had three slots of the final color and
two of the opposite color. It was therefore a group with
several nodes and five slots. Its singleton with two slots
cannot supply the two inputs going to a common vertex.

Suppose now that $T$ has several nodes. Let $\ell$ count the
singletons $x$ adjacent to two claw leaves. No two are adjacent to the
same pair of leaves, since they would form a $K_{2,3}$ with
$c$ and the pair. Thus $1\le\ell\le3$. Write the link at $x$
as $x,p_x,v_x,A_x$, where $A_x$ denotes the one or two slots
in $Y$ attached to $v_x$. The vertex $p_x\in Y$ is a port.
Write $y(x)$ for the claw leaf missed by $x$.
All such $x$ belong to $X$. Each of their two slots goes to a
different leaf, so the remaining incident edge is $xp_x$.

We use the following choice repeatedly. Direct a tree path
from $x$ to any node containing a neighbor $z$ of $y(x)$.
By the path rule of Section~\ref{sec:far}(iii), on any one link of
the path we can expose the inner vertex nearer the destination.
Indeed, use $a$ vertices in $T$ to choose $x$ and expose only
$z$ and this inner vertex, then add $y(x)$ to dominate $c,z$.
The path between two of the $\ell$ singletons can be used
in either direction. On any link off the path we normally
choose the inner vertex farther from the path. We may choose
its mate instead if the branch beyond the link has a node
neighbor of $y(x)$. Root that branch at this neighbor and expose
it, since $y(x)$ covers it. If the branch has parameter $e$, this
uses $e$ vertices in the branch and one on the link, exactly as
before. None of the choices on the original path changes.

Table~\ref{tab:clawports} summarizes the cases in which we
obtain a contradiction by exhibiting an admissible port.
For each other port outside the indicated exceptions we need
only one direction of compatibility, and the choices may depend
on that port. Each possible exception in $X$ is the mate of
the exposed port, hence already adjacent to it in $J$.

\begin{table}[htbp]
\centering
\small
\caption{Port choices in Proposition~\ref{prop:exist} under the strong
count. An exception is relevant only if it is a port.}\label{tab:clawports}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
& & \multicolumn{2}{c}{Possible exceptions}\\
\cmidrule(lr){3-4}
Case & Exposed port in $Y$ & In $Y$ & In $X$\\
\midrule
$\ell\ge2$ & $p_x$ & $p_w$ & $v_x$\\
$\ell=1$, both sides merged & $p$ & none & none\\
$\ell=1$, blue side initial, red side merged & $h$ & $p$ & $j$\\
\bottomrule
\end{tabular*}
\end{table}

\medskip
\noindent\textit{At least two singletons are adjacent to two leaves.}
Delete the $\ell$ singletons and their links, leaving a group
$R$, nonempty since a tree consisting only of leaves
would have two nodes and $t=4$. Consequently $R$ has $t-2\ell$ slots in $X$
and $\sum_x|A_x|$ in $Y$, with the sum over the deleted singletons.
Call the deleted nodes $x,w$ and, if present, $u$.
If $R$ is merged it has at least five slots, since four would
give opposite singletons, one of them adjacent to two claw leaves.
A singleton of $R$ with two remaining slots cannot be adjacent to
two claw leaves, by the choice of $\ell$. By simplicity
its two slots therefore belong to different $A$-sets.
If there is one, call it $b$ and name the sets $A_x,A_w$.
Such a $b$ exists when $\ell=3$ and $R$ is merged, by the
monochromatic observation above. For $t=5$ the leaf adjacent to
both $x,w$ is saturated, so order them with $y(w)$ the port.

The path from $w$ to $x$ exposes $p_x$ on its last link and
selects $y(w)$ and, if present, $p_u$. For a port $v_w$ or
$v_u$ we use the reverse direction of compatibility. Here $t=6$.
Indeed, if $t=5$, then $\ell=2$ and $R$ has one $X$ slot.
The color count for an initial block, or the lower bound of
five slots for a merged $R$, forces four $Y$ slots, so neither
$v_x$ nor $v_w$ is a port. With $t=6$ the leaf missed by the
corresponding singleton has two node neighbors. Direct a path
from that singleton to one of them other than $x$. Its first
link permits us to expose $v_w$ or $v_u$, respectively, while
the branch to $x$ selects $p_x$.

Fix a port $h$ of $R$ and realize its maximum far side.
If both $A_w,A_x$ meet that side, attach $w,x$ there. The
path from $w$ to $x$ exposes $p_x$ and selects $h$ on a
branch. Otherwise $b$ exists and is near. Indeed, without
$b$ we have $\ell=2$, and five slots in $R$ would force such
a singleton at the last merge. Thus in the absence of $b$,
$R$ has six slots and both $A$-sets have size two. No
singleton carries two remaining slots, so Lemma~\ref{lem:near}(i)
forces both sets to meet the far side.

Attach $w,x$ at $b$. Since $b$ is near and one of $A_x,A_w$ has
no far slot, at most one far slot lies in their union. If $u$ exists,
there are no $X$ slots in $R$ and at least two slots are far. We can
therefore attach $u$ at a far slot of $A_u$, and $u$ is adjacent to
$y(w)$. Otherwise $\ell=2$ and $t=6$ by Lemma~\ref{lem:near}(i).
If exactly two slots were far, they would be at a single vertex by
Section~\ref{sec:colors}. Such a vertex must meet both $A_x$ and $A_w$,
which is impossible. Thus at least three slots are far. Both $X$ slots
must be far, including one leading to $y(w)$. In either case
the branch beyond the link of $h$ contains a neighbor of $y(w)$.
Rooting that branch there selects $h$ while the path from $w$
to $x$ still exposes $p_x$. This proves the first row of
Table~\ref{tab:clawports}, contradicting Lemma~\ref{lem:port}.

\medskip

\noindent\textit{Exactly one singleton is adjacent to two leaves.}
Write $x,p,v,A_x$ for its link and $y_1,y_2,y_3$ for the leaves,
where $y_3=y(x)$. Remove $x$ and its link to obtain $R$.
No singleton of $R$ has two remaining slots, since it would
either be adjacent to two claw leaves or send two edges to $v$.
If $t=5$, the three $X$ slots of $R$ would require two $Y$
slots, giving a group with five slots and several nodes,
which has such a singleton. Hence $t=6$. Mark the four
$X$ slots. Label the two going to $y_3$ red and the two going
to $y_1,y_2$ blue. The other slots go to $v$.

If $R$ has one node, $J$ has only the port $p$ and possibly
$v$. This contradicts $3$-edge-connectivity if $J$ does not
span $G$, and simplicity if it does, since $p,v$ are already
adjacent. Hence $R$ has several nodes and cannot have just five
slots. Its six slots occur at distinct vertices. Apply
Lemma~\ref{lem:six}(a), with $d$ the parameter of $R$.
As $a=d+1$, we may choose $d+2$ vertices in $J$.

If both $D,E$ have several nodes, Lemma~\ref{lem:six}(b)
gives $d+1$ vertices dominating $R$ and meeting all three
labels, with any one port of $R$ prescribed. Given a selected blue
vertex, add the one of $y_1,y_2$ not adjacent to it. This leaf
dominates $c,x$, and the other two selections cover $y_3,v$.
Only $p$ may be missed. Since $v$ has two attachments,
all other ports of $J$ are in $R$. Thus $p$ is admissible.

Suppose that at least one side is an initial block.
The second row of Table~\ref{tab:mergecolors} is impossible.
There $E$ is merged and $D$ sends its four $Y$ slots in pairs
to $\lambda,v$, so $D$ too is merged. Thus both sides have
two $X$ outputs. If each has one
red and one blue, select $x,y_3$ and the inner vertex of the
last link next to an initial block. In that block prescribe
the attachment of $v$ and dominate the blue vertex and all
nonterminals at the cost of its parameter by
Lemma~\ref{lem:prescribe}, since the two specified vertices
have opposite colors. In the other side expose the red vertex
at the cost of its parameter. All vertices are dominated, as
$y_3$ covers both red vertices, $x$ covers $p,y_1,y_2$ and the
chosen inner vertex covers the inputs of the initial block
and its partner. The cost is $d+2$, a contradiction.

\medskip
\noindent\textit{Both red outputs on one side.}
Their side cannot be initial, since with four slots it would
send two edges to $y_3$, and with five it would send two pairs
to two vertices. Thus the blue side is initial. Take $L=D$ if $E$ is
initial and $L=K$ in Figure~\ref{fig:six} otherwise. In the
latter case the link $\beta,r,J_0,K$ has two attachments
to $J_0$ by the proof of Lemma~\ref{lem:six}(a).
In either case $L$ has two red outputs, two inputs in $X$
and a slot $a'$ in $Y$. The inputs go to $\lambda$ and $a'$ to $v$
if $L=D$, and to $J_0$ and $\mu$, respectively, if $L=K$.
Thus $L$ is merged, as its four $X$ slots go in pairs to two vertices.

At a last merge in $L$ a singleton $u$ supplies two slots,
necessarily an input and a red output by simplicity. Write its
link as $u,h,j,Z$, where $h\in Y$ is a port, and let $w$ be
the other input. Use $w$ instead of $u$ for the outside link.
The path from $x$ to $u$ exposes $h$, since $y_3$ is adjacent to $u$.
It enters $Z$ at $a'$ or $w$ and leaves via an attachment of
$j$. For $L=D$ attach $v$ at $a'$ or in $E$. For $L=K$
attach $v$ in $D$ and $\mu$ at $a'$ or $\beta$.

Outside $Z$, apart from $h,p$ and possibly $j$, the only port
is $\mu$ if $L=D$ and $r$ if $L=K$. Entry at $a'$ selects
this port on the branch to $E$ or to $\beta$, respectively.

It remains to prescribe a port in $Z$. The slots of $Z$ are $a',w$, the other red
output and one or two attachments to $j$. With five slots,
Lemma~\ref{lem:near}(i) puts an attachment of $j$ on the
far side. To apply (ii) to $a',w$, observe that each pair splitting
off comes from a singleton and is monochromatic. It cannot consist
of $a',w$, which have opposite colors, or of the two attachments to
$j$, by simplicity. The other red output has color opposite to the
attachments. Hence every such pair contains exactly one of $a',w$.
We may choose a far entry and a far attachment independently, putting
the required port on a branch.

With four slots and a port, $Z$ consists of two opposite singletons.
Enter at $a'$, which is also adjacent to $j$. The other singleton
is adjacent to $y_3$, so the branch choice permits either inner
vertex. This proves the last row of Table~\ref{tab:clawports}.
Thus $h$ is admissible, again contradicting Lemma~\ref{lem:port}.

\medskip

\noindent\textit{Moving the claw.}
We have proved for every such partition that $T$ consists of
one node and $t=6$. Thus $T$ and the claw together exhaust
$G$ by connectivity, and $G-N[c]$ is a nontrivial block.
For any vertex $z$ of this block we can delete another vertex
so that a tiling of the remainder has $z$ as a center.
Indeed, on the first defining cycle incorporating $\{z\}$,
let $i$ be its position, with indices taken cyclically. Delete
one vertex at $i+2$ and tile the rest of that position. Group
the positions from $i+3$ through $i+1$ consecutively in threes.
The last group is $(i-1,i,i+1)$, with $z$ as center. At each
subsequent step keep this tiling and group the other positions
in threes.

For any $z$ at distance two from $c$, move a common neighbor
from the claw at $c$ to the path centered at $z$. This gives
a partition of the same type with claw center $z$. Connectivity
now allows every vertex in $X$ to be the center. On a $4$-cycle
take such a vertex as $c$. The opposite vertex has degree at
most one in $G-N[c]$, contrary to the minimum degree of a
nontrivial block. Thus $G$ contains no $4$-cycle. Since $G$ is bipartite, it has girth at
least six. Cheng, Shen and Zhang~\cite[Corollary~1.6]{CSZ} now give $\gamma(G)\le n/3$,
the required contradiction.
\end{proof}

\section{The structure of a minimal shore}\label{sec:five}
Choose an inclusion-minimal shore $M$ as in Proposition~\ref{prop:exist}. Write
\[
 |M|=3a+2,\qquad F=G-M,\qquad n(F)=3b,\qquad
 \partial M=\{p_1x_1,p_2x_2,p_3x_3\},
\]
where we interchange colors if necessary so that $p_i\in M\cap X$. Thus $a+b=k$ and~\eqref{eq:minimal} holds.

\begin{proposition}\label{prop:five}
$G[M]$ is isomorphic to $K_{2,3}$.
\end{proposition}

We prove the proposition through the rest of this section. Suppose that it fails. The two
color classes in $M$ differ in size by one, and each vertex of the smaller class has three
neighbors in $M$. Hence $|M|>5$, and $M$ contains no $K_{2,3}$ by minimality.

\subsection{Exposing and prescribing terminals}
Say that $p_j$ is \emph{selectable} if we can prescribe it with at most $a$ selections in $M$ when
the other two terminals are exempt. Recall that exposing $p_i$ with $a$ choices requires
domination of both other terminals.

\begin{lemma}\label{lem:ordered}
If two terminals are individually exposable, neither is selectable. There are distinct $i,j$
such that $p_i$ is not exposable and $p_j$ is not selectable. For any such choice, $D=M-p_i$
is a critical block. If a terminal $p_h\ne p_i$ has a common neighbor with $p_i$, then $p_h$
is selectable.
\end{lemma}
\begin{proof}
First, some terminal is not selectable. Otherwise replace $M$ by a $K_{2,3}$, joining its
three vertices $z_i$ of degree two to the respective $x_i$. The smaller graph has a
dominating set of size at most $b+1$. Suppose $q$ of its vertices lie in the copy. We
restore $M$ with at most $a+q-1$ selections, including $p_i$ whenever $z_i$ was chosen.

If only vertices of the form $z_i$ were chosen in the copy, at least one was chosen. Use
selectability for one of them and add the other $q-1$ corresponding terminals. Each unchosen
$z_j$ was covered by $x_j$, which now covers $p_j$. If a vertex in the other class was
chosen, then $q\ge2$ and at most $q-1$ terminals are required.
Use Lemma~\ref{lem:vertex}(ii) to dominate $M$ with $a+1$
selections including one required terminal if any, and add
at most $q-2$ others. This would dominate $G$ with at most
$a+b$ vertices.

If two terminals $p_j,p_h$ are individually exposable, neither is selectable. Indeed
neither $x_j$ nor $x_h$ can be prescribed individually in $F$ by
Proposition~\ref{prop:cut}. By Lemma~\ref{lem:twins} and the observation
following Corollary~\ref{cor:coincide}, they have the same two neighbors $u,v$ in $F$. Adjoining $x_j,x_h,u,v$
to $M$ gives a shore of order $3(a+2)$ with three cut edges. If $p_h$ were selectable, use
that choice and add $x_j$. This exposes the third terminal $p_i$ of $M$ in the enlarged
shore with only $a+1$ selections, contrary to Proposition~\ref{prop:cut}(ii). Interchange
$j,h$ for the other assertion. Since some terminal is not exposable by
Proposition~\ref{prop:cut}(iii), we can now choose distinct $i,j$ as claimed.

Fix any nonexposable $p_i$. By Proposition~\ref{prop:cut},
$3\gamma(M)-|M|=1$. Hence an optimal partition of $M$ has a
small part. Distinguish one and fix the others. No minimum
partition can have $p_i$ as a singleton, since discarding it
would expose $p_i$.

In every first tree the node blocks therefore avoid $p_i$,
since we could reroot there. The strong count holds by
Lemma~\ref{lem:square}, also at claw leaves since the claw
center stays outside when we adjoin a leaf. Contracting $F$
to a vertex gives $M$ as a vertex deletion with at most two
terminals in the node blocks of any first tree. Hence
\eqref{eq:delexpand} gives~\eqref{eq:leaf} on $M$.

Consequently $D=M-p_i$ is tiled except for a singleton. It is connected since its cut has
size four, and $\gamma(D)>a$ since $p_i$ is not exposable. Grow a tree in $D$ from the
singleton. A tree with a link would have just four slots, two at each of two
opposite-colored singletons. The two slots going to $p_i$ would then be at the same vertex.
Thus $D$ is a single critical block.

Finally, if $p_h$ is adjacent to one neighbor of $p_i$, apply Lemma~\ref{lem:prescribe} in $D$ to
prescribe $p_h$ and dominate the other neighbor. These vertices have opposite colors. This
dominates every nonterminal of $M$, proving selectability.
\end{proof}

\subsection{The tree at the nonselectable terminal}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:five}]
Fix $i,j$ as in Lemma~\ref{lem:ordered}, with remaining index $h$.
Thus $p_i$ is nonexposable and $p_j$ is not selectable.
Tile $U=D-p_h$. Apply Lemma~\ref{lem:force} at $p_j$, since
prescribing it in $U$ with $a$ selections would make it selectable.
Write $p_jtx$ for its path, $r$ for its other neighbor,
$T$ for the tree from $x$
and $d$ for its parameter. Throughout, the strong count holds
also at deleted vertices and centers of the paths by~\eqref{eq:minimal}
and Lemma~\ref{lem:square}, since all node blocks lie in $U=M-\{p_i,p_h\}$.
The slots are one or two in $X$ to $t$, including $xt$, and
at most four in $Y$ to $p_i,p_h$. Three are impossible by color
and four would require two edges to $t$, contrary to the strong count.
Hence $T$ has five or six slots, of which at least three
lead to $p_i,p_h$ together. These terminals each have only two
neighbors in $M$, so both are reached.

With $d+1$ selections dominate $T$ and prescribe attachments
of $t,p_h$. If $p_h$ is nonexposable we may use an attachment of
$p_i$ in place of that of $p_h$. Call a port \emph{usable} if it
can be included in such a choice. The remainder
$W=U-(V(T)\cup\{p_j,t\})$ is tiled by $a-d-1$ copies of $P_3$.
Choosing $r$ in $T$ as above or prescribing it in $W$ at the tiling
cost would cover $p_j$ and expose a nonexposable terminal with
$(d+1)+(a-d-1)=a$ selections.

Count as exceptions the unusable ports and the incidences at
$t,p_i,p_h$ left over from the six possible slots.
Since no node vertex of $T$ is adjacent to $p_j$, either $r$ is
an unusable port or $r\in W$. In the latter case apply
Lemma~\ref{lem:force} at $r$ in $W$. No vertex of $W$ is a
terminal of $M$, and the only edge from $W$ to $p_j$ is $rp_j$,
which is not counted. Thus each missing incidence at a node vertex
of the new tree leads to $t,p_i,p_h$ or to a port of $T$.
A usable port would allow us to expose its neighbor in the new
tree and prescribe the port, again covering $p_j$ within the same
bound. Hence $r\in W$ requires at least two exceptions.
If there are exactly two, both are in $X$, since their edges
come from the other leaf of the path containing $r$, in $Y$, by
the strong count in Section~\ref{sec:colors}.

Suppose all remaining slots lie at distinct vertices. If $T$
has a link, each side of a last merge contributes at least three
slots by the strong count. Thus all six slots occur. For each port
apply Lemma~\ref{lem:near}(i) to the pair leading to $t$ and to
the pair leading to $p_h$. Section~\ref{sec:far}(i) then makes
the port usable. If $T$ has just one node, it has no ports.
In either case there is no unusable port, and at most one of
the six incidences at $t,p_i,p_h$ remains available. This rules
out both possibilities for $r$.

Two slots at one vertex must therefore occur at a singleton $s$
adjacent to both $p_i$ and $p_h$. Merge it last along $s,u,v,R$.
Each of $p_i,p_h$ has at most one further attachment in $R$.
These attachments, if both present, are distinct. Otherwise
Lemma~\ref{lem:prescribe} in $D$ lets us prescribe $p_h$ and dominate
$p_j$ and all nonterminals with $a$ selections, since $n(D)>4$.
The two common neighbors of $p_i,p_h$ would be covered by $p_h$,
contrary to criticality.

The parameter of $R$ is $d-1$. Select $s$, use $d$ selections in $R$
to prescribe attachments of $t,v$, and take the centers in $W$.
This exposes $p_j$ with $a$ selections. By Lemma~\ref{lem:ordered},
$p_h$ is selectable since it shares $s$ with $p_i$, and hence
nonexposable since $p_j$ is exposable.
Thus any port with a $t$-attachment on its maximum far side is
usable, including $u$. Indeed, this side retains at least two slots.
If it retained only $X$-slots, there would be two at one singleton
by Section~\ref{sec:colors}, both leading to $t$. Thus a $Y$-slot
is available as well, and Section~\ref{sec:far}(i) applies.

Let $f,g$ count the attachments of $t,v$ in $R$, respectively,
and let $h_0$ count its slots to $p_i,p_h$. Each number is one or two.
In the order $(X,Y)$ the slot counts in $R$ are $(f+g,h_0)$.
Restoring the link to $s$ removes the $g$ slots to $v$ and adds
two at $s$, giving $(f,2+h_0)$ in $T$. Table~\ref{tab:attachments}
lists the possibilities. Indeed, $f=1$ forces $h_0=2$ since $T$
has at least five slots, and $f+g=3$ excludes $h_0=1$ by
four-slot parity in $R$.

\begin{table}[htbp]
\centering
\caption{Slot counts at the last merge $s,u,v,R$, in the order $(X,Y)$.}
\label{tab:attachments}
\small
\begin{tabular*}{.82\linewidth}{@{\extracolsep{\fill}}cccc@{}}
\toprule
$(f,g)$ & $h_0$ & Slots of $R$ & Slots of $T$\\
\midrule
$(2,2)$ & $1$ or $2$ & $(4,h_0)$ & $(2,2+h_0)$\\
$(1,2)$ or $(2,1)$ & $2$ & $(3,2)$ & $(f,4)$\\
$(1,1)$ & $2$ & $(2,2)$ & $(1,4)$\\
\bottomrule
\end{tabular*}
\end{table}

\emph{Case $f=g=2$.}
Any singleton contributing two slots in $R$ must be adjacent to
both $t$ and $v$. Apply Lemma~\ref{lem:near}(i) separately to the
two pairs of attachments. For each port of $R$ we can attach $s$
on its far side via a far attachment of $v$, keeping a far
attachment of $t$. Thus all ports are usable, since $v$ is not
a port. At most one exception remains, a contradiction.

\emph{Case $f+g=3$.}
The counts $(3,2)$ exclude an initial block. At a last merge
a singleton $c$ contributes two slots, necessarily one each to
$t,v$. Write its link as $c,H,q,L$. Removing $c$ leaves one
$X$-slot and two $Y$-slots, together with the attachments to $q$
in $Y$. A single attachment would give $(1,3)$, so there are two.
By Lemma~\ref{lem:near}(i) every port in $L$ can have $c$ on its
far side and is therefore usable.
Only $H$ and whichever of $t,v$ has a single attachment can be
exceptions. Both are in $Y$, whereas $r\in W$ would require two
exceptions in $X$. Thus $r$ is an unusable port and $r\in\{H,v\}$.
Now $p_jtcrp_j$ is a square in $D$. The terminals of $D$ are
$p_j,p_h,s$ and the neighbor of $p_i$ in $L$. Hence $p_j$ is the
only terminal on the square and the remaining neighbor of $c$
is a nonterminal, contradicting Lemma~\ref{lem:square}(ii).

\emph{Case $f=g=1$.}
Under the strong count a merged group with four slots has just
two nodes, singletons of opposite colors. This would put the two
$Y$-slots at one vertex, so $R$ is an initial block.
The only possible exceptions are $t,v\in Y$, again excluding
$r\in W$. Thus $r=v$. Only $u,t$ have spare incidences, forcing $W$ empty
and $ut$ an edge by $3$-edge-connectivity. Choose $t,p_h$ and
in $R$ prescribe the attachment of $v$ and dominate that of
$p_i$ and all nonterminals by Lemma~\ref{lem:prescribe}, since
the attachments have opposite colors. As $W$ is empty, $a=d+1$.
The total is $2+(d-1)=a$, and only $p_i$ can be undominated,
a final contradiction.
\end{proof}

\section{Six terminals and two crossing cuts}\label{sec:remainder}

Fix a copy of $K_{2,3}$ given by Proposition~\ref{prop:five}.
Write $\ell,r$ for its two vertices in $Y$ and $z_1,z_2,z_3$ for its
vertices in $X$. Let $w_i$ be the neighbor of $z_i$ outside the copy and
put $N_i=N(w_i)\setminus\{z_i\}$. The $w_i$ are distinct by
$3$-edge-connectivity. Set
\[
  \Omega=\{\ell,r,z_1,z_2,z_3,w_1,w_2,w_3\},\qquad
  R=G-\Omega,\qquad n(R)=3m.
\]
Thus $k=m+2$. We call the members of the $N_i$ the terminals of $R$ (Figure~\ref{fig:omega}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fig]
\draw[rounded corners=5pt,fill=black!4] (-.86,-1.84) rectangle (5.6,1.84);
\draw[rounded corners=5pt,fill=black!4] (7.8,-2.06) rectangle (11.65,2.06);
\node at (1,-1.48) {$\Omega$};
\node at (10.42,0) {$R$};
\foreach \i/\y/\a in {1/1.27/a,2/0/b,3/-1.27/c}{
 \draw (0,.66)--(2.32,\y)--(0,-.66);
 \draw (2.32,\y)--(4.58,\y)--(7.8,\y+.36);
 \draw (4.58,\y)--(7.8,\y-.36);
 \node[dot,label=above:$z_{\i}$] at (2.32,\y) {};
 \node[emptydot,label=above:$w_{\i}$] at (4.58,\y) {};
 \node[dot,label=right:$\a$] at (7.8,\y+.36) {};
 \node[dot,label=right:$\a'$] at (7.8,\y-.36) {};
 \draw[very thin] (7.8,\y+.36) circle (5.2pt);
 \node at (9.17,\y) {$N_{\i}$};
}
\node[emptydot,label=left:$\ell$] at (0,.66) {};
\node[emptydot,label=left:$r$] at (0,-.66) {};
\end{tikzpicture}
\caption{The six terminals of $R$. Proposition~\ref{prop:transversal} permits a choice of the circled vertices, one from each pair, for which the remaining graph is tileable.}\label{fig:omega}
\end{figure}

\begin{lemma}\label{lem:sixterm}
The pairs $N_1,N_2,N_3$ are disjoint. The graph $R$ is connected and
bridgeless. Moreover, the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Even if all the vertices in any two pairs are exempt from
domination, at least $m$ vertices are required in $R$.
\item Each pair is contained in some dominating set of $R$ of size $m$.
No such set meets two pairs.
\item Terminals in different pairs have distinct neighborhoods in $R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Whenever the two vertices of $N_i$ can be joined to the other two
$w_j$ in a matching without creating a multiple edge, the rewiring of
Lemma~\ref{lem:rewire} applies. By minimality a dominating set of size at most $m$
exists in the smaller graph. It must contain $N_i$ and avoid the
other two pairs.
Thus $N_i$ is disjoint from both of them.

If $h$ belongs to all three pairs, then $\Omega\cup\{h\}$ is a
nine-vertex shore of a $3$-edge cut. Its dominating set
$\{w_1,w_2,z_3\}$ contains two of its terminals.
If, say, $N_1=N_2=\{s,t\}$, the five vertices of the copy together with
$w_1,w_2,s,t$ form another nine-vertex shore of a $3$-edge cut, in which
$\{z_1,w_2\}$ exposes $z_3$. Both conclusions contradict
Proposition~\ref{prop:cut}. In the remaining case, for each $i$ the
two sets $N_i\setminus N_j$, $j\ne i$, are nonempty and their union is
$N_i$. Choosing distinct representatives gives the required matching.
This proves disjointness.

For (i), a set of at most $m-1$ vertices dominating $R$ except for $N_i\cup N_j$
could be completed by $w_i,w_j,z_t$, where $\{i,j,t\}=\{1,2,3\}$.
In the rewired graph the two remaining $w_j$ are unchosen, so the
chosen vertices dominate $R$ even after the new edges are removed.
This gives the first part of (ii). A dominating set of size $m$ meeting $N_i$ and $N_j$
could be completed by $\ell,z_t$. For (iii), rewire one of the two
terminals to the other's $w_j$. Equal neighborhoods in $R$ would
make them interchangeable in the smaller graph, although one is
forced in and the other forced out.

Every component of $R$ contains a terminal. If two terminals from
different pairs lie in different components, combine the restrictions
of the corresponding minimum dominating sets, choosing independently
in each component. This contradicts (ii), so $R$ is connected.

Suppose $pq$ is a bridge, with sides $P,Q$ containing $p,q$,
respectively. Each side contains at least two terminals by
$3$-edge-connectivity of $G$. A side with three terminals is impossible
since, counting the end of the bridge, the color counts on its cut
would differ by two or four. Say $P$ contains two terminals. They
belong to different pairs $N_i,N_j$, since otherwise adjoining $w_i$
would give a cut of size two in $G$. Thus each of these pairs meets
both sides.

Take minimum dominating sets $D_i,D_j$ containing the respective
pairs. If they have unequal sizes on $P$, combine the smaller
restriction on $P$ with the smaller restriction on $Q$ and add $p$.
If the sizes agree, order the states of $p$ within $P$ from
undominated to dominated but unchosen to chosen. Use on $P$ the
restriction with the higher state and on $Q$ the other set. This
does not increase the help needed by $p$ or decrease the help
available to $q$. Either way we obtain a dominating set of size at
most $m$ meeting both pairs, a contradiction.
\end{proof}

In particular, any shore of a $3$-edge cut of $G$ contained in $R$
contains at most one terminal of $R$. Indeed, it is a proper subset
of $R$ and at least two edges of its cut belong to $R$.

\Needspace{10\baselineskip}
\subsection{Choosing one terminal from each pair}

\begin{proposition}\label{prop:transversal}
The pairs can be labeled $N_1=\{a,a'\}$, $N_2=\{b,b'\}$,
$N_3=\{c,c'\}$ so that $R-\{a,b,c\}$ is tileable.
\end{proposition}

\begin{proof}
Let $J=G-w_1z_1$. Since $n(J)=3m+8$ and
$\gamma(J)\ge\gamma(G)=m+3$, we have $3\gamma(J)-n(J)\ge1$.
By~\eqref{eq:excess}, an optimal partition of $J$ has a small part.
As $n(J)\equiv2\pmod3$, the edge-deletion case of~\eqref{eq:delexpand}
applies. Thus by~\eqref{eq:leaf} we can delete $w_1$ and a neighbor
$a\in N_1$ from $J$ and tile the remaining vertices.

Each path meeting both $\Omega-\{w_1\}$ and $R-a$ uses $w_2$
or $w_3$. These crossing paths use altogether one or four of
the seven vertices on the first side, by reduction modulo three.
If four, they are $z_2w_2b$ and $z_3w_3c$ as required.
If one, say $w_2$, it cannot be the center, since then the $m-1$
centers remaining in $R$ would dominate everything except possibly
$\{a\}\cup N_2$. Thus the path is $w_2bv$, with $b\in N_2$.
Now $R-\{a,b\}$ consists of $m-1$ copies of $P_3$ and a singleton $v$.

Suppose the desired tiling does not exist. Grow a tree $T$ from $v$
in $R-\{a,b\}$. By Lemma~\ref{lem:sixterm}(i) it cannot be
dominated at cost zero. No remaining terminal lies in a node block.
Indeed, exposing $a'$ or $b'$ would contradict Lemma~\ref{lem:sixterm}(i),
while deleting a node vertex in $N_3$ would give the desired tiling.
Thus all remaining slots are in $Y$ and lead to $a,b$. With three slots
the tree would be a single block. Two of its edges would go to the same
vertex in $\{a,b\}$, and adjoining that vertex would give a cut of size
at most two with $\Omega$ still outside. Four slots of one color cannot
belong to a single block. Consequently $T$ has several nodes and
exactly four slots, two leading to each of $a,b$. It admits no
saving, since adding $a,b$ and the outside centers would then give a
dominating set of size at most $m$ meeting two pairs.

By Lemma~\ref{lem:fourchoices}(i) a singleton $s$ contributes two
slots at the last merge. It is adjacent to both $a$ and $b$. The other side $Q$
has two $Y$ outputs and inputs in $X$, so it has four slots by
the color count. Its inputs lie at distinct vertices by simplicity
and its outputs do too, since otherwise $a,b$ have the same
neighborhood in $R$, contrary to Lemma~\ref{lem:sixterm}(iii).
Thus all four slots of $Q$ are at distinct vertices.
As $Q$ admits no saving, Lemma~\ref{lem:fourchoices}(i) forces
$Q$ to be a node block.

The only port of $T$ is now the inner vertex next to $s$.
Hence at most one edge of $R$ leaves $T\cup\{a,b\}$.
The set is proper, since the other four terminals of $R$
could occur in $T$ only at ports. This contradicts bridgelessness.
\end{proof}

\subsection{Common neighbors of the three omitted vertices}\label{sec:shared}

Fix $a,b,c$ and a tiling of $R-\{a,b,c\}$ as in
Proposition~\ref{prop:transversal}. We keep this tiling for all
three choices of the starting vertex. First grow a tree
$T$ of parameter $d$ from $a$ in $R-\{b,c\}$.
Lemma~\ref{lem:sixterm}(i) excludes both a full choice at cost
zero and the presence of $b'$ or $c'$ in a node block. All remaining
slots of $T$ are therefore of three types,
\[
\begin{array}{ccl}
 A & (X) & \text{at $a$ and possibly $a'$, leading to $w_1$},\\
 B & (Y) & \text{leading to $b$},\\
 C & (Y) & \text{leading to $c$}.
\end{array}
\]
Write $x=|A|$ and $y=|B|+|C|$. There cannot be just three slots,
since $1\le x\le 2$. With four slots we necessarily have $x=y=2$.

Form $J$ on $T\cup\{b,c\}\cup\Omega$ from the edges retained
in $T$ in Section~\ref{sec:choices}, the edges of the remaining slots, the edges
within $\Omega$, and $bw_2,cw_3$. The unused $m-d-1$ paths
tile $G-V(J)$. Taking their centers leaves
$k-(m-d-1)=d+3$ selections for $J$.

Mark the slots in $B\cup C$. We cannot meet a mark. Indeed,
if we do so in $B$, adding the $m-d-1$ centers of the outside paths
dominates $R$ except possibly $N_1\cup N_3$ with at most $m-1$
vertices, contrary to Lemma~\ref{lem:sixterm}(i). The case of
$C$ is symmetric. Nor can we save a vertex with only marked
slots exempt. Adding $b,c$ and the same centers would dominate
$R$ with at most $m$ vertices meeting two pairs, contrary to
Lemma~\ref{lem:sixterm}(ii).

If $T$ consists of a single node, the color count permits only
$(x,y)=(1,4)$ or $(2,2)$. In the former case adjoining $b,c$
to the node gives a shore of a $3$-edge cut contained in $R$
with three terminals of $R$, contradicting Lemma~\ref{lem:sixterm}.
In the latter case $|B|=|C|=1$. Otherwise both $Y$-slots
lead to, say, $b$, so $T\cup\{b\}$ is a component of $R$
missing $c$. Expose $a$ at cost zero and add $w_1,w_2,z_3$.
Only $c$ may be undominated. The only ports of $J$ are $b,c,w_2,w_3$, and
$w_2$ is chosen. The only possible exceptions for $c$ are
$b$ of its own color and its neighbor $w_3$ of the opposite
color. Thus $c$ is admissible, contrary to Lemma~\ref{lem:port}.

Hence $T$ is merged. The $A$-slots are at distinct vertices,
so Lemma~\ref{lem:fourchoices}(ii) gives $y\ge3$.

\begin{proposition}\label{prop:common}
The vertices $a,b,c$ are pairwise at distance two in $R$.
\end{proposition}
\begin{proof}
Suppose $b,c$ have no common neighbor. Then all slots are at
distinct vertices, so Lemma~\ref{lem:fourchoices}(ii) gives
$x=2$ and $y=4$. In particular $|B|=|C|=2$.
Apply Lemma~\ref{lem:six}(a) with colors interchanged and labels
$B,C,A$ in place of red, blue and $v$, respectively.
Write the last link as $D,\lambda,\mu,E$. If $E$ is merged,
let $\beta$ be the singleton given by the lemma and $r$ the port
next to $\beta$ on its link within $E$.

The ports of $J$ are the tree ports and $w_2,w_3$.
Direct a path from an $A$-slot to a $B$- or $C$-slot in a
different node. On a specified link of the path let $p$ be the
inner vertex nearer the start. Section~\ref{sec:far}(iii) gives
$d$ selections in $T$ prescribing the destination and exposing
only the start and $p$. For a destination in $B$, add
$\{w_1,w_3,z_2\}$, and for one in $C$, add $\{w_1,w_2,z_3\}$.
Indeed, $w_1$ covers the start, the destination covers $b$ or $c$,
and the three additions dominate $\Omega$ and the remaining vertex
of $\{b,c\}$. This exposes $p$ in $J$ with $d+3$ selections.

Table~\ref{tab:terminalpaths} specifies the paths. We check
compatibility with $p$ one port at a time. Within a group
traversed by the path, we may prescribe a port by putting both
ends of the segment there on its maximum far side. Its link then
lies on a branch, with the port nearer the child.

\begin{table}[htbp]
\centering
\caption{Paths from an $A$-slot and the port exposed in $J$.}
\label{tab:terminalpaths}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llc@{}}
\toprule
Side $E$ & Directed path & $p$\\
\midrule
Initial & From the $A$-slot of $E$ to a paired output of $D$ & $\mu$\\
Merged, $\beta$ carries $A$ & From $\beta$ through $r$ to a $B$- or $C$-slot & $r$\\
Merged, $\beta$ lacks $A$ & From $D$ through $\mu,\beta,r$ to another output of $E$ & $r$\\
\bottomrule
\end{tabular*}
\end{table}

If $E$ is initial, its only input is in $X$, so $\mu$ is a port
in $Y$. The paired outputs of $D$ are in $Y$. For each port of
$D$ choose an input and a paired output on its maximum far side.
At least one of $w_2,w_3$ is chosen in the completion, leaving
at most one exception, of the same color as $\mu$.
Thus $\mu$ is admissible, contrary to Lemma~\ref{lem:port}.

Now let $E$ be merged. If $\beta$ carries $A$, we may end at
any $B$- or $C$-slot. To reach $D$, leave $E$ by its other input,
which is distinct from $\beta$ since both inputs lead to $\mu$.
Thus the path starts along the link from $\beta$ through $r$.
If $\beta$ does not carry $A$, all three outputs of $E$ are
in $Y$ and the paired outputs of $D$ carry $A$. Start at one of
these, enter $E$ at $\beta$ and continue through $r$.
The other two outputs of $E$ carry different labels since $\beta$
carries the repeated label.

In either case both destination labels are available, so each
of $w_2,w_3$ is compatible with $r$. For a port in $D$ choose
a far input and a far paired output, ending in $D$ in the second
row of the table and starting there in the third. For each port
of $E$ other than $r$, its maximum far side contains $\beta$
and another output by Lemma~\ref{lem:six}(a). End at that output.
Thus $r$ is admissible, again a contradiction.

Hence $b,c$ have a common neighbor. Permuting the three pairs
and growing a new tree from $b$ or $c$ with the fixed tiling
gives a common neighbor for each remaining pair. Since $a,b,c$ are distinct
and all in $X$, each distance is two.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Two crossing cuts}\label{sec:crossing}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
No vertex is adjacent to all three of $a,b,c$, since it would be
isolated in the tiled graph $R-\{a,b,c\}$. As each of $a,b,c$ has
degree two in $R$, Proposition~\ref{prop:common} gives a $6$-cycle
\[
   a\,y_{ab}\,b\,y_{bc}\,c\,y_{ac}\,a .
\]
Denote the neighbor of $y_{ij}$ off this cycle by $p_{ij}$. These
neighbors belong to $R$ and need not yet be assumed distinct.

Again grow the tree from $a$ in $R-\{b,c\}$. As proved in
Section~\ref{sec:shared}, at least three of the four edges
from $b,c$ into $R$ lead to node blocks. Thus $y_{bc}$ and at
least one of $y_{ab},y_{ac}$ lie in node blocks. The former has
degree one and forms a singleton node. The latter belongs to the
block $D$ containing $a$, since distinct node blocks have no edges
between them. Thus $D$ is nontrivial. Its minimum degree is at least
two, so it contains both neighbors $y_{ab},y_{ac}$ of $a$ and
their respective neighbors off the cycle. Consequently
\[
     p_{ab},p_{ac}\in D,\qquad p_{bc}\notin D.
\]
The slots $aw_1,y_{ab}b,y_{ac}c$ survive every merge. We claim that
$D$ contributes only these three at its first merge. The
other side contributes at least two and the total never
exceeds six. If $D$
contributed four, the total would reach six. From then on
each merge involving this group replaces two slots of one
color by two of one color. The final six slots include
exactly two in $X$, so the number in $X$ just after the first
merge must be even. The other side contributes two slots of one color.
Thus the four from $D$, which include both colors, split
evenly. Restoring its one or two inputs of one color gives
a color difference of one or two in the initial block $D$,
impossible by Section~\ref{sec:colors}.

Consequently all other cut edges of $D$ go to one inner
vertex $\alpha$. Let $i\in\{1,2\}$ be their number. Removing
$y_{ab},a,y_{ac}$ from $D$ leaves a set with $2+i$ cut edges,
including the $i$ edges to $\alpha$. If $i=2$, add $\alpha$,
reducing the cut by one. Its third neighbor in this case is
its paired inner vertex. Thus $\alpha\ne p_{bc}$, since the
singleton node $y_{bc}$ cannot be adjacent to $\alpha$. In either case the resulting set $L_a$ satisfies
\[
    |\partial L_a|=3,\qquad
    p_{ab},p_{ac}\in L_a,\qquad p_{bc}\notin L_a .
\]
Interchanging $a,b$ gives a shore $L_b$ with cut size three
containing $p_{ab},p_{bc}$ and excluding $p_{ac}$ (Figure~\ref{fig:cross}).
These containments force $p_{ab},p_{ac},p_{bc}$ to be pairwise distinct.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fig]
\foreach \v/\ang in {a/90,bc/-90,b/210,c/330,ab/150,ac/30}{\coordinate (\v) at (\ang:1.34);}
\draw (a)--(ab)--(b)--(bc)--(c)--(ac)--cycle;
\foreach \v/\pos in {a/above,b/below left,c/below right}{
 \node[dot,label=\pos:$\v$] at (\v) {};}
\foreach \v/\ang/\pos in {ab/150/above,ac/30/above,bc/270/left}{
 \draw (\v)--(\ang:2.5);
 \node[emptydot,label=\pos:$y_{\v}$] at (\v) {};
 \node[dot,label=\pos:$p_{\v}$] at (\ang:2.5) {};}
\begin{scope}[xshift=7.68cm,yshift=-.32cm]
\draw[fill=black!7] (-1.2,0) ellipse (2.62cm and 1.42cm);
\draw[fill=black,fill opacity=.08,draw opacity=1] (1.2,0) ellipse (2.62cm and 1.42cm);
\node at (-2.73,.74) {$L_a$};
\node at (2.73,.74) {$L_b$};
\foreach \v/\x in {ac/-2.55,ab/0,bc/2.55}{
 \node[dot,label=below:$p_{\v}$] at (\x,0) {};}
\node at (3.8,1.4) {$\Omega$};
\end{scope}
\end{tikzpicture}
\caption{The forced six-cycle and the two resulting shores. The three labeled neighbors witness the two differences and the intersection. The set $\Omega$ lies outside the union.}\label{fig:cross}
\end{figure}

\Needspace{8\baselineskip}
The three vertices $p_{ab},p_{ac},p_{bc}$ and $\Omega$ witness
four nonempty regions $C_1,\ldots,C_4$. Every edge between regions
lies in at least one cut, so
\[
 12\le\sum_{i=1}^4|\partial C_i|
 \le 2\bigl(|\partial L_a|+|\partial L_b|\bigr)=12.
\]
Every region has cut size three and hence odd order by cubicity.
Yet $L_a$ also has odd order and is the union of two regions,
a contradiction.
\end{proof}

\Needspace{11\baselineskip}
\paragraph{Use of generative AI.}
We used AI tools to explore proof strategies and refine the exposition,
among other tasks. Revisions to the manuscript are ongoing.

\paragraph{Data availability.}
No datasets were generated or analyzed in this work.

\begingroup
\small
\phantomsection
\pdfbookmark[1]{References}{refsec}

\endgroup

\Needspace{9\baselineskip}
\begingroup
\small
\vspace{1em}
\noindent\textsc{Zhen Liu}\\
\noindent Center for Discrete Mathematics, Fuzhou University, Fujian 350003, China\\
\textit{Email address:} \href{mailto:1552580575@qq.com}{1552580575@qq.com}\par
\medskip
\noindent\textsc{Chuanshu Wu}\\
\noindent Center for Discrete Mathematics, Fuzhou University, Fujian 350003, China\\
\textit{Email address:} \href{mailto:cswu97@126.com}{cswu97@126.com}\par
\endgroup

\end{document}